\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=23.8mm,vmargin=26mm,headheight=15pt,footskip=13mm]{geometry}
\usepackage{amsmath,amsthm}

\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\usepackage{enumitem,titlesec}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp constants in Chen’s multilinear inequalities and couplings of beta laws},pdfauthor={Zirun Nie},pdflang={en}}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\titleformat{\section}{\bfseries\fontsize{15bp}{19bp}\selectfont}{\thesection.}{.5em}{}
\titleformat{\subsection}{\bfseries\fontsize{13bp}{19bp}\selectfont}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{12pt}{4pt}
\titlespacing*{\subsection}{0pt}{7pt}{2pt}
\newtheoremstyle{main}{5pt}{5pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\norm}[1]{\lVert#1\rVert}
\DeclareMathOperator*{\esssup}{ess\,sup}

\newcommand{\st}{\mathbb S}

\newcommand{\DD}{\mathcal D}

\newcommand{\PP}{\mathcal P}

\begin{document}
\begin{center}
{\bfseries\fontsize{20bp}{24bp}\selectfont Sharp constants in Chen’s multilinear inequalities\\and couplings of beta laws\par}
\vspace{4pt}
{\bfseries\fontsize{14bp}{18bp}\selectfont Zirun Nie}\\
Qiuzhen College, Tsinghua University\\[5pt]
Version 1.0, 31 December 2026
\end{center}
\textbf{Abstract.}
We solve the limiting Gressman inequality in Ting Chen’s Question~4 for every admissible exponent tuple. The Cauchy profile is extremal in dimension $n$ exactly when every normalized exponent is at most $2n$. As the largest exponent crosses this threshold in dimension at least two, the logarithmic loss of the Cauchy profiles is exponentially small in the reciprocal excess. We determine its prefactor with an exponentially smaller error and give uniform expansions of the extremizers on two reciprocal radial scales. The proof uses a general coupling theorem. For beta laws with a common second parameter and means summing to one, a coupling with constant sum exists exactly when no first parameter exceeds the second. We construct the coupling by specifying return times in a process with one active state at each time.

For all admissible exponents a minimization over probability measures on the simplex gives the sharp determinant constant and recovers every extremizer. Up to a common affine change of variables and separate scalar multiples, there is exactly one extremizing tuple. We give finite approximations with certified errors, affine compactness of extremizing sequences and a quadratic stability estimate for rearranged densities.

For the distance-product part of Question~4 we prove attainment and compactness throughout the finite trilinear range and recover the sharp constant and all extremizers as limits of finite vertex sets. The corresponding result holds for any number of functions under strict subset inequalities. We also answer the question after Chen’s Theorem~3.7 by giving the full boundedness criterion, including critical subsets. On the finite boundary we obtain sharp factorizations for four functions and for multiplicative edge exponents of every order.

\section{The limiting Gressman inequality}
For $n\ge1$ put $m=n+1$ and let
\[
 D(x_1,\ldots,x_m)=\big|\det[(x_i,1)]_{i=1}^m\big|,
 \qquad x_i\in\R^n .
\]
This is $n!$ times the volume of the simplex with the indicated vertices. Chen \cite[Question~4 and (1.5)]{chen} asked for sharp constants and extremizers in a family of inequalities related to fractional integration. In the determinant case, taking $u_i=|f_i|^{1/\gamma}$ and $d_i=\gamma p_i$, where $\gamma=\sum_i1/p_i$, gives
\begin{equation}\label{eq:main}
 \prod_i\norm{u_i}_{d_i}\le C(d)\,
 \esssup_{x_1,\ldots,x_m}D(x_1,\ldots,x_m)\prod_i u_i(x_i).
\end{equation}
The sharp constant in Chen’s formulation is $C(d)^\gamma$. We use nonnegative functions and product Lebesgue measure. Throughout the determinant argument,
\begin{equation}\label{eq:admissible}
 d_i>n,\qquad a_i=1/d_i,\qquad \sum_i a_i=1,\qquad
 \beta_i=1-na_i.
\end{equation}
Thus $\beta_i>0$ and $\sum_i\beta_i=1$.

Chen established the range of boundedness and obtained the sharp diagonal inequality with $d_i=n+1$ \cite[Theorems~3.3 and 4.6]{chen}. In a lecture at the 2016 Harmonic Analysis Conference in Honor of Michael Christ in Madison, Carbery \cite[slides 20--22]{carbery} distinguished the sharp weak-type problem for sets from the strong limiting Gressman inequality, presenting Chen’s extremizers on the diagonal. Gressman's determinant integrals \cite{gressman} motivate this terminology. Tolmachev \cite{tol} subsequently solved the two-function distance problem for arbitrary exponents and norms. The two-function problem in dimension one is included in \eqref{eq:main}. Starting in dimension two, a single pair of opposite points no longer determines the geometry of a maximizing tuple.

The main difficulty off the diagonal already occurs when the level sets are concentric balls. At radii $e^{t_i}$ the largest determinant comes from an orthogonal basis after rescaling the final coordinate. The squares of the entries of its final unit row must sum to one. The norms prescribe a different distribution of radii in each slot, so the optimal rescaling may have to vary with the tuple. The measure in Theorem~\ref{thm:main} records exactly those squared entries. This also explains the obstruction in Theorem~\ref{thm:beta}.

Write $H(q)=-q\log q-(1-q)\log(1-q)$ with $0\log0=0$. Let $\PP_\beta$ consist of the probability measures on $\Delta=\{q\in[0,1]^m:\sum_iq_i=1\}$ with barycenter $\beta$. For $\pi\in\PP_\beta$ let $q_i(s)$ be the decreasing quantile of its $i$th coordinate, $0<s<1$. Put
\[
 K_i(s)=\int_0^s(q_i(v)-\beta_i)\,dv,
 \qquad
 J(\pi)=\sum_i\int_0^1
 \left[a_i\log\frac{a_i}{K_i(s)}-a_i-\frac12 H(q_i(s))\right]\,ds .
\]
A constant coordinate gives $J=+\infty$. Otherwise $K_i$ is positive and concave on $(0,1)$, vanishes at both ends and dominates a positive multiple of $\min(s,1-s)$. In particular $J$ is finite.

\begin{theorem}\label{thm:main}
The sharp constant in \eqref{eq:main} is
\begin{equation}\label{eq:sharp}
 \log C(d)=\log|\st^{n-1}|+\min_{\pi\in\PP_\beta}J(\pi).
\end{equation}
Every minimizer gives the same normalized radial extremizers. To recover them, set
\[
 T_i(s)=c_i+\int_{1/2}^s \frac{a_i}{K_i(v)}\,dv.
\]
The coordinates satisfy $0<q_i(s)<1$ almost everywhere. Choose $c_i$ so that the lower median, under uniform $s$, of
\[
 T_i(s)-\tfrac12\log\frac{1-q_i(s)}{q_i(s)}
\]
is zero. Define $U_i$ by
\begin{equation}\label{eq:profile}
 U_i(e^{T_i(s)})^{d_i}=e^{-nT_i(s)}/T_i'(s).
\end{equation}
The $T_i$ map $(0,1)$ onto $\R$. The nonzero equality tuples in \eqref{eq:main} are precisely
\[
 u_i(x)=b_iU_i(|A(x-z)|)\quad\text{a.e.},\qquad
 b_i>0,\quad A\in GL_n(\R),\quad z\in\R^n.
\]
Here and below a nonzero tuple has no component zero almost everywhere.
\end{theorem}

The minimization concerns scalar marginal quantiles with a common constraint. Section~\ref{se:finite} supplies an alternative computation with an explicit error. The condition for Chen’s diagonal profiles to persist has a particularly simple form.

\begin{theorem}\label{thm:beta}
The functions $u_i(x)=(1+|x|^2)^{-1/2}$ attain the sharp constant if and only if
\[
 \max_i d_i\le 2n.
\]
Equivalently, writing $\alpha_i=(d_i-n)/2$, there exist jointly distributed random variables
\[
 Q_i\sim{\rm Beta}(\alpha_i,n/2),\qquad \sum_i Q_i=1 \quad\text{a.s.}
\]
In this case
\[
 C(d)=\prod_i\left(\pi^{n/2}\frac{\Gamma(\alpha_i)}
 {\Gamma(d_i/2)}\right)^{a_i}.
\]
If some $d_i>2n$ the sharp constant is strictly larger than this product, and no single component of an extremizer can be a positive multiple of a Cauchy profile composed with an invertible affine map. If all $d_i=n+1$, the squares of the coordinates of a uniform point on $\st^n$ give the coupling.
\end{theorem}

For example, $(d_1,d_2,d_3)=(4,8/3,8/3)$ in dimension two gives the same Cauchy profile in all three slots. Moving to $(5,5/2,5/2)$ forces a change of profile. The borderline case asks for a coupling of a uniform variable and two $\operatorname{Beta}(1/3,1)$ variables with sum one. A Dirichlet law with these marginals would have to have total parameter both $2$ and $4/3$. Section~\ref{sec:mixability} proves a coupling theorem for arbitrary positive real parameters. Section~\ref{sec:radial} identifies the beta laws as the marginals required by equality in the determinant problem.

\subsection{The first correction at the threshold}

For $n\ge2$ consider any fixed admissible point $d^*$ at which $\max_i d_i^*=2n$. The maximizing index is unique, since $\sum_i\beta_i=1$ and each $\beta_i>0$. Number it first. For nearby admissible $d$ on the side $d_1>2n$, put
\[
 b=n/2,\qquad s=(d_1-2n)/2,\qquad
 \alpha_i=(d_i-n)/2,\qquad \alpha_1=b+s .
\]
Write $\mathrm B$ for the beta function. Set
\begin{equation}\label{eq:tailconstants}
 K=\frac{1}{(b+s)\mathrm B(b+s,b)},\qquad
 D_j=\frac1{b\mathrm B(\alpha_j,b)}\ (j>1),\qquad
 D=\sum_{j>1}D_j,\qquad R=(D/K)^{1/s}.
\end{equation}
The ratio at the Cauchy profiles is denoted by $C_{\rm ball}(d)$, the gamma product in Theorem~\ref{thm:beta}.

\begin{theorem}\label{thm:onset}
There exists $\omega_0>0$ such that as $d\to d^*$ through admissible points with $s>0$,
\begin{equation}\label{eq:onset}
 \log\frac{C(d)}{C_{\rm ball}(d)}
 =\frac{D s^2 R^{b+1}}
 {2(b+1)(b+s+1)\,[2b(b+1)+(2b+1)s]}
 +O(R^{b+1+\omega_0}).
\end{equation}
Here $D$ and $K$ are evaluated at the moving point $d$. Writing $D^*,K^*$ for their limits, we have $0<D^*<K^*$ and
\[
 \lim_{d\to d^*,\ s>0}
 (d_1-2n)\log\!\left(\log\frac{C(d)}{C_{\rm ball}(d)}\right)
 =-2(b+1)\log(K^*/D^*).
\]
\end{theorem}

The scale $R$ comes from the tails that first conflict. The first beta variable has lower tail asymptotic to $Kt^{b+s}$. For the other variables, the sum of the upper tails at $1-t$ is asymptotic to $Dt^b$. These events must be disjoint for $t<1/2$ and require the first variable to be less than $t$. The two leading terms agree at $R$. Section~\ref{sec:onset} shows that moving the two conflicting quantiles to their geometric mean gives the full coefficient in \eqref{eq:onset}. In particular, the leading equivalent is $Ds^2R^{b+1}/[4b(b+1)^3]$, and the error in the displayed formula is smaller than $s^N R^{b+1}$ for every fixed $N$.

The extremizers change on two reciprocal scales. Theorem~\ref{thm:onsetprofiles} gives an expansion uniform over all radii. In the first slot the change in the logarithmic profile is concentrated at radii of order $R^{-1/2}$ and larger. In each other slot it accumulates by radius $R^{1/2}$.

\section{Beta marginals with a common second parameter}\label{sec:mixability}

We call probability laws \emph{jointly mixable} if they admit a coupling with constant sum. Only sum one occurs below. In this section the parameters $\alpha_i$ and $b$ are independent of the determinant problem.

\begin{theorem}\label{thm:mixability}
For $m\ge2$, let $\alpha_1,\ldots,\alpha_m,b>0$ satisfy
\[
 \sum_{i=1}^m\frac{\alpha_i}{\alpha_i+b}=1.
\]
There is a coupling $X_i\sim\operatorname{Beta}(\alpha_i,b)$ with $\sum_i X_i=1$ almost surely if and only if $\max_i\alpha_i\le b$.
\end{theorem}

Necessity follows from the two tails. For distinct $i,j$, the event $X_j>1-\varepsilon$ implies $X_i<\varepsilon$. The probabilities have orders $\varepsilon^b$ and $\varepsilon^{\alpha_i}$, respectively. When $m=2$ the mean condition and the bound force both shapes to be $b$, and we use $X_2=1-X_1$.

For $m\ge3$ the decreasing-density theorem of Wang and Wang \cite[Theorem~3.2]{ww} gives the conclusion when $b\ge1$ and all $\alpha_i\le1$. With $b>1$ larger first parameters give densities with interior modes. To treat all positive parameters at once, we construct a process that displays one color at each time. After its first visit, the indicator of each color alternates between independent exponential holding times and exponential absences. A discounted occupation time then has the required beta law.

The difficulty is that the absence rates depend on the color. We allow the next color to depend on the time spent in one distinguished color. We first establish an obstruction to the simpler Markov construction, then derive the return-time equations and construct a positive kernel solving them.

\subsection{An obstruction for Markov occupation laws}

For one indicator the beta law of an exponentially filtered two-state signal is classical. See for example Singh et al.\ \cite[(5)]{singh}. The joint problem involves the successive returns to every state at once. For unequal first parameters in Theorem~\ref{thm:mixability}, even an arbitrary stationary Markov chain on the given colors fails. The following moment calculation is related to the marginal formulas of Dietz, Lippitt and Sethuraman \cite[Theorems~2.18--2.19 and Corollary~2.20]{dls}.

\begin{proposition}\label{prop:trace}
Let $a_i',b_i'>0$ with $\sum_i a_i'/(a_i'+b_i')=1$. There exists a stationary time-homogeneous continuous-time Markov chain $Y$ on $\{1,\dots,m\}$ with
\[
 X_i=\int_0^\infty e^{-u}\mathbf{1}_{\{Y(u)=i\}}\,du
 \sim\operatorname{Beta}(a_i',b_i')
\]
for every $i$ if and only if all the sums $a_i'+b_i'$ are equal.
\end{proposition}
\begin{proof}
Let $M$ be the generator, $\tau_i=a_i'+b_i'$ and $\mu_i=a_i'/\tau_i$. Stationarity forces $\Pr(Y(0)=i)=\E X_i=\mu_i$. Order the $k$ times in the moment integral. Each successive gap contributes a transition probability $(e^{tM})_{ii}$ integrated against an exponential. The first time contributes $1/k$ and the ordering gives $k!$. Thus
\[
 \E X_i^k=(k-1)!\,\mu_i\prod_{j=1}^{k-1}[(jI-M)^{-1}]_{ii}.
\]
Taking ratios of consecutive moments gives an identity at all positive integers, hence an identity of rational functions
\[
 [(sI-M)^{-1}]_{ii}=\frac{s+a_i'}{s(s+\tau_i)}
 =\frac{\mu_i}{s}+\frac{1-\mu_i}{s+\tau_i}.
\]
The trace is the logarithmic derivative of $\det(sI-M)$, so its residues are integers. At $-\tau$ with $T=\{i:\tau_i=\tau\}$ nonempty, the residue is $|T|-\sum_{i\in T}\mu_i$. This is an integer only for $T$ equal to the full set.

Conversely, if all $\tau_i=\tau$, use a chain that redraws its state independently with probabilities $\mu_i$ at the times of a Poisson process of rate $\tau$. Start it with those same probabilities. Its return probability at time $t$ is $\mu_i+(1-\mu_i)e^{-\tau t}$, so the same moment calculation gives the required laws.
\end{proof}

\subsection{A coupling by discounted occupation times}\label{sec:renewal}
Let $m\ge3$, $b>0$, $\alpha_i>0$ and
$\sum_{i=1}^m\alpha_i/(\alpha_i+b)=1$.
Write $p_i=\alpha_i/b$ and $\beta_i=p_i/(1+p_i)$.
Designate the first index as a distinguished state and put $p=p_1$.
The following criterion uses kernels on the other $m-1$ states.
For $s>0$ put $z=(1+s)^{-1}$.

\begin{lemma}\label{lem:rotation}
Suppose there are nonnegative finite measures $G_{ij}$ on $[0,\infty)$
for $i,j\ge2$, with
\[
 \sum_{j=2}^m G_{ij}(dt)=(1-p)\delta_0(dt)+p e^{-t}\,dt,\qquad
 G_{ii}(\{0\})=0 .
\]
Let $P_{ij}(s)=\int e^{-st}G_{ij}(dt)$. Suppose for $s>0$ that
\[
 \big[P(s)(I-zP(s))^{-1}\big]_{ii}
 =\frac{p_i z}{(1-z)(1+p_i z)},\qquad i\ge2 .
\]
Then there are $Q_i\sim\operatorname{Beta}(\alpha_i,b)$ with
$\sum_i Q_i=1$ almost surely.
\end{lemma}
\begin{proof}
Start at any state $i\ge2$, remain there for an exponential time of rate
one, and independently draw $(t,j)$ with law $G_{ij}(dt)$ in row $i$.
If $t>0$, spend time $t$ in state one before moving to $j$.
If $t=0$, move directly to $j$. Repeat with fresh randomness. The
successive holding times outside state one are independent exponentials
of rate one, so this defines a process $Y(v)$ for all $v\ge0$.
Its indicator of state one alternates between independent exponential
holding times of rates $1$ when present and $p$ when absent. Indeed the
row sum makes the decisions to insert a visit independent Bernoulli
trials of parameter $p$, with independent rate-one visit lengths on
success. A geometric sum of the intervening rate-one holding times has
rate $p$. The choice of the next label may depend on an inserted visit
length, but the row law of the subsequent insertion is always the same.

For a state $i\ge2$, let $F_i(s)$ be the Laplace transform of the time
from departure from $i$ to first return, with value zero assigned to
the integrand on nonreturn. The expected sum of discounted visits back
to $i$, timed from a departure, is
\[
 H_i=\sum_{k\ge1}z^{k-1}(P^k)_{ii}.
\]
There are $k-1$ intervening ordinary holding times in the $k$th term,
and $P$ accounts for the inserted visits. The series converges since
the row sums of $zP$ are strictly below one. At the first return the
construction restarts independently. Thus $H_i=F_i(1+zH_i)$, and
the assumed diagonal gives
\[
 F_i(s)=\frac{H_i}{1+zH_i}=\frac{p_i}{s+p_i}.
\]
Letting $s$ decrease to zero shows certain return. After its first
visit the indicator of $i$ therefore alternates between independent
exponential times of rates $1$ when present and $p_i$ when absent.
In particular, the absence of an instantaneous self-transition makes
each sampled holding time a complete visit.

All states are visited almost surely. Indeed the strong law applied
to successive complete cycles gives the limiting fraction of time
$\beta_i$ for each visited state and zero for each unvisited state.
These fractions sum to one and all $\beta_i$ are positive with sum one.

For $T>0$ put
\[
 Q_i(T)=\int_0^\infty e^{-u}{\bf1}_{\{Y(T+bu)=i\}}\,du .
\]
These coordinates sum to one. For each fixed $i$ the sampled indicator
converges in finite-dimensional distributions as $T\to\infty$ to
the stationary two-state chain with entrance rate $\alpha_i$ and exit
rate $b$. This follows by conditioning on the finite first visit time
and using the transition probability
$\beta_i+(1-\beta_i)e^{-(\alpha_i+b)u}$ from presence to presence
over a rescaled interval $u$. No Markov property of the entire label
process is needed. Integrating over $0<u_1<\cdots<u_k$ and changing
to successive gaps gives, by dominated convergence,
\[
 \lim_{T\to\infty}\E Q_i(T)^k
 =\beta_i\prod_{j=1}^{k-1}
 \left(\beta_i+(1-\beta_i)\frac{j}{j+\alpha_i+b}\right)
 =\frac{(\alpha_i)_k}{(\alpha_i+b)_k},\qquad k\ge1 .
\]
Indeed the initial gap contributes $1/k$ and the other gaps carry
the exponential weights of rates $k-1,\ldots,1$, with the factor $k!$
from ordering the times. These are precisely the beta moments, which
determine the laws on $[0,1]$. Any weak subsequential limit of the
joint laws on the compact simplex gives the required coupling.
\end{proof}

\subsection{A positive kernel with prescribed return times}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:mixability}]
Assume $m\ge3$ and number the colors so that $p=p_1=\max_i p_i\le1$. All matrix indices range over $\{2,\ldots,m\}$. Put $R=1-p+pz$. The row sum of $P$ in Lemma~\ref{lem:rotation} must be $R$. We first choose $H=P(I-zP)^{-1}$ with the prescribed diagonal and row sums, then prove that the inverse formula yields nonnegative measures.

Put
\[
 h_i=\frac{(1+p)p_i}{1+p_i},\quad
 H_0=\frac R{1-zR},\quad
 H_i=\frac{p_i z}{(1-z)(1+p_i z)},\quad
 A_i=\frac{H_i-h_iH_0}{1-h_i}.
\]
The mean condition gives $\sum_i h_i=1$. Every $h_i$ lies strictly between zero and one. With $\delta_{ij}$ the Kronecker symbol, take
\[
 H_{ij}=A_i\delta_{ij}+(H_0-A_i)h_j .
\]
This gives diagonal $H_i$ and row sum $H_0$. The choice has a simple purpose. As $s$ decreases to zero the diagonal proportions $H_i/H_0$ tend to $h_i$. We use the same vector $h$ to specify the relative weights of all off-diagonal entries in a row. The resulting rank-one perturbation can be inverted explicitly. We have $H_i<H_0$ from
$R(1+p_i z)-p_i z(1+pz)=1-p+p(1-p_i)z>0$.

For use in the inverse put
\[
 r=1+s,\quad
 \theta_i=\frac{p-p_i}{1-pp_i},\quad
 \ell_i=p_i+\theta_i,\quad
 L_i=\frac1{r+\ell_i},\quad c_i=p_i p\theta_i^2.
\]
Here $p_i<1$ for $i\ge2$ and $0\le\theta_i\le p$. Substitution using $1-zR=(1-z)(1+pz)$ gives
\begin{align*}
 A_i&=-\frac{p-\theta_i+p_i pz}{(1+p_i z)(1+pz)},\\
 1+zA_i&=\frac{1+\ell_i z}{(1+p_i z)(1+pz)},&
 \widetilde A_i=\frac{A_i}{1+zA_i}
 &=-(p-\theta_i)-c_i L_i .
\end{align*}
In particular $I+zH$ is a positive diagonal matrix plus a rank-one term with positive vectors. The determinant after division by the diagonal determinant is
$1+z\sum_i h_i(H_0-A_i)/(1+zA_i)>0$.
Let $P=H(I+zH)^{-1}$. Its row sum is $H_0/(1+zH_0)=R$. Subtracting the diagonal $\widetilde A_i$ leaves a rank-one matrix whose rows are proportional to $(h_j/(1+zA_j))_j$. This follows by applying the rank-one inverse formula to $P=(I-(I+zH)^{-1})/z$. Since
\[
 (1+zA_j)^{-1}=(1+pz)(1-\theta_j L_j),
\]
the row sums determine every entry. With $D=\sum_j h_j\theta_j L_j$ they give
\begin{equation}\label{eq:kernelP}
 P_{ij}=\widetilde A_i\delta_{ij}
  +h_j\frac{(1-\theta_i+p/r+c_i L_i)(1-\theta_j L_j)}{1-D}.
\end{equation}

The negative terms in \eqref{eq:kernelP} require a positivity check at the level of measures. Set $B_{ij}=p-(1-\theta_i)\theta_j\ge p\theta_i$ and denote the numerator of the fraction by $K_{ij}$. Since $1/r-L_j=\ell_j L_j/r$, expansion gives
\[
 K_{ij}=1-\theta_i+B_{ij} L_j+pp_jL_j/r+c_iL_i-c_i\theta_jL_iL_j .
\]
Consequently
\begin{align*}
 &\frac{K_{ij}}{1-D}-(1-\theta_i)-B_{ij} L_j\\
 &\qquad=\frac{(1-\theta_i)D+pp_j L_j/r+c_iL_i+
                 (B_{ij}D-c_i\theta_jL_i)L_j}{1-D}.
\end{align*}
Each $L_i$ and $1/r$ is the Laplace transform of a positive exponential density, up to normalization. The last parenthesis is a nonnegative combination of the $L_k$ since $h_i\ge p_i$ and
\[
 B_{ij}h_i\theta_i\ge p p_i\theta_i^2=c_i\ge c_i\theta_j.
\]
Also $D(0)<1$, so $(1-D)^{-1}=\sum_{k\ge0}D^k$ is the transform of a finite positive measure. Products correspond to convolution. The displayed remainder therefore represents a positive measure of nonzero mass, by the term $pp_j L_j/r$.

For the diagonal, $h_i(1-\theta_i)=p-\theta_i$ and
$h_i B_{ii}\ge p_i p\theta_i\ge c_i$. These bounds absorb both terms of $-\widetilde A_i$ in \eqref{eq:kernelP}. Thus all entries represent finite positive measures. The diagonal has no mass at zero by taking $s\to\infty$. The row sum $R$ gives the required row law by uniqueness of Laplace transforms, and $I-zP=(I+zH)^{-1}$ gives the prescribed return transforms. Lemma~\ref{lem:rotation} completes the proof.
\end{proof}

\subsection{A sufficient criterion with unequal second parameters}
The same construction permits different holding rates for the ordinary states. For example, it gives a coupling with sum one for
$\operatorname{Beta}(11,11)$, $\operatorname{Beta}(4,12)$ and $\operatorname{Beta}(5,15)$. Their means are $1/2,1/4,1/4$, and their total parameters $22,16,20$ are distinct, so Proposition~\ref{prop:trace} excludes a stationary Markov chain on the three labels. For general unequal second parameters we give the following sufficient condition.

\begin{theorem}\label{thm:hetero}
Let $m\ge3$, $\alpha_i,b_i>0$, $\tau_i=\alpha_i+b_i$,
$\beta_i=\alpha_i/\tau_i$ and $\sum_i\beta_i=1$.
Write $p=\alpha_1$, $b=b_1$, $\tau=\tau_1$.
If for every $i\ge2$
\[
 \tau_i\le\tau,\qquad b_i\ge p,\qquad
 b b_i(\tau_i-b)\ge p^2\alpha_i ,
\]
then variables of laws $\operatorname{Beta}(\alpha_i,b_i)$ admit a
coupling with sum one. In particular this applies if $b$ is the smallest
second parameter, $\tau$ the largest total parameter, and
$\alpha_1\le\min_{i\ne1}b_i$.
\end{theorem}
\begin{proof}
For the last assertion, when $p\le b$ the third condition follows
from $b_i\ge b$. When $p>b$ and $b_i\ge p$, use $\alpha_i\le b$
(which follows from $\tau_i\le\tau$) to get
$b b_i(\tau_i-b)-p^2\alpha_i
\ge b p(p-b)-(p^2-bp)\alpha_i\ge0$.

As before, matrices and sums use indices $i\ge2$. The construction
spends an exponential time of rate $b_i$ in state $i$, then either
moves directly to the next ordinary state or inserts a visit to state
one. In place of the row law in Lemma~\ref{lem:rotation} use
\[
 \sum_j G_{ij}(dt)=(1-p/b_i)\delta_0(dt)
                  +(p/b_i)b e^{-bt}\,dt .
\]
The indicator of state one has independent exponential absence times
of rate $p$ even though the ordinary holding rates vary. Indeed, from
an ordinary state $i$, the time until leaving it may be generated by
competing independent clocks of rates $p$ and $b_i-p$.
If the former wins, insert a visit of rate $b$. If the latter wins,
move directly to an ordinary state, and the first clock may be kept
running by memorylessness. Destination labels are drawn using the
conditional row law given the inserted time, allowing zero.

Put $T=\operatorname{diag}(s+b_i)$, $Z=\operatorname{diag}(b_i)T^{-1}$
and $P_{ij}=\int e^{-st}G_{ij}(dt)$.
The other return transforms require
\[
 H=P(I-ZP)^{-1},\qquad H_{ii}=\frac{\alpha_i(s+b_i)}{s(s+\tau_i)} .
\]
Indeed the first-return transform is then
$H_{ii}/(1+Z_{ii}H_{ii})=\alpha_i/(s+\alpha_i)$.
The occupation argument of Lemma~\ref{lem:rotation} applies without
time rescaling, since the indicator rates are already $\alpha_i,b_i$.

We prescribe $Q=HT^{-1}$. For $s>0$ let
\[
 R_i=1-\frac{p}{b_i}\frac{s}{s+b},\quad L=\frac{s+b}{s(s+\tau)},
 \quad h_i=\frac{\tau\alpha_i}{b\tau_i},\quad
 A_i=\frac{\alpha_i/[s(s+\tau_i)]-h_iLR_i}{1-h_i}.
\]
The $h_i$ are positive and sum to one. Put
$Q_{ij}=A_i\delta_{ij}+(LR_i-A_i)h_j$.
The diagonal is the required one and $1+b_iLR_i=L(s+b_i)$.
Consequently $P=Q(I+\operatorname{diag}(b_i)Q)^{-1}T$
has row sums $R_i$, since
$(I+\operatorname{diag}(b_i)Q)\mathbf{1}=LT\mathbf{1}$.
To verify the inverse and its positivity define
\begin{align*}
 \theta_i&=\frac{bb_i(\tau-\tau_i)}{bb_i-p\alpha_i},
 &\lambda_i&=\tau_i+\theta_i,& L_i&=\frac1{s+\lambda_i},\\
 c_i&=\frac{p\alpha_i\theta_i^2}{bb_i^2},
 &d_i&=\frac{b-\theta_i}{b_i},& e_i&=\frac{pb}{b_i}.
\end{align*}
Here $bb_i-p\alpha_i>0$ since $h_i<1$.
The hypotheses give $0\le\theta_i\le\min(p,b)$ by multiplication
by this positive denominator.

Using $(1-h_i)(b-\theta_i)=b_i-p$, direct substitution gives
\[
 1+b_i A_i=\frac{(s+b_i)(s+\lambda_i)}{(s+\tau)(s+\tau_i)},
 \qquad \frac{(s+b_i)A_i}{1+b_iA_i}=-h_i d_i-c_iL_i.
\]
Thus the rank-one inverse has strictly positive scalar denominator
$L\sum_i h_i(s+b_i)/(1+b_iA_i)$ and gives
\[
 P_{ij}=-\delta_{ij}(h_i d_i+c_iL_i)
 +h_j\frac{(d_i+e_i/(s+b)+c_i L_i)(1-\theta_j L_j)}{1-D},
 \quad D=\sum_i h_i\theta_iL_i .
\]
Write $K_{ij}$ for the numerator in the fraction and
$B_{ij}=e_i-d_i\theta_j$. A useful cancellation is
\[
 B_{ij}h_i\theta_i-c_i\theta_j
 =\frac{h_i\theta_i b}{b_i}
   \left(p-\theta_j\frac{\tau_i}{\tau}\right)\ge0 .
\]
In addition $B_{ij}\ge0$ and $h_iB_{ii}\ge c_i$,
the latter by the same identity when $\theta_i>0$.
Finally
\[
 \frac{K_{ij}}{1-D}-d_i-B_{ij}L_j
 =\frac{d_iD+e_i(\tau_j-b)L_j/(s+b)+c_i L_i+
         (B_{ij}D-c_i\theta_j L_i)L_j}{1-D}.
\]
All terms on the right are nonnegative measure transforms,
since $\tau_j\ge b$ and $D(0)<1$. The two subtractions on the
diagonal of $P$ are covered by the removed terms $d_i+B_{ii}L_i$.
Taking $s\to\infty$ gives zero diagonal mass at zero. The computed
row sums give precisely the claimed row laws, completing the proof.
\end{proof}

\section{Convex lifts and compactness}\label{sec:lift}

Write $w=(x,t)\in\R^n\times\R$ and $b_i=d_i-n-1>-1$. The relevant weighted volume is
\[
 V_i(B)=\frac{d_i}{2}\int_B |t|^{b_i}\,dw.
\]
For symmetric convex bodies $B_i$ with interior, define
\[
 \DD(B_1,\ldots,B_m)=\max_{w_i\in B_i}|\det[w_1\ \cdots\ w_m]|.
\]
A symmetric body here means a convex body symmetric about the origin.

\begin{lemma}\label{lem:lift}
The sharp constant in \eqref{eq:main} equals the supremum of
\begin{equation}\label{eq:body}
 \frac{\prod_i V_i(B_i)^{a_i}}{\DD(B_1,\ldots,B_m)}.
\end{equation}
Every nonzero extremizing tuple agrees almost everywhere with the continuous functions $u_i(x)=1/\norm{(x,1)}_{B_i}$ of an extremizing tuple of bodies, where the denominator is the Minkowski functional of $B_i$.
\end{lemma}
\begin{proof}
On the upper half-space use the coordinates $w=r(x,1)$ with Jacobian $r^n$. The symmetric union of the segments $[-u_i(x)(x,1),u_i(x)(x,1)]$ has $V_i$ equal to $\int u_i^{d_i}$. Conversely the upper endpoint of the ray in $B_i$ gives $u_i$. The equator is null, and continuity and density extend a determinant bound on the open upper hemispheres to all directions.

For measurable inputs with finite supremum and positive norms, take the values at Lebesgue points only. At any tuple of these points the essential bound holds, since simultaneous approximation from a product of positive-measure sets is possible. It persists on taking closed convex hulls of the symmetric segments, by multilinearity. Each hull contains a ball about zero, since a positive-measure set of $x$ spans $\R^{n+1}$ after adjoining the last coordinate. Fixing balls in the other $n$ slots bounds the length of every vector in the remaining slot by the determinant bound divided by the product of their radii. Thus the hulls are compact convex bodies. Their gauges give majorants almost everywhere, which must agree with the original functions at equality.
\end{proof}

Steiner symmetrization parallel to any horizontal unit vector $e$ preserves all $V_i$ and decreases $\DD$ weakly. In fact, for fixed projections onto $e^\perp$ the determinant is a linear form $\sum_i c_i r_i$ in the coordinates along $e$. On intervals of midpoints $m_i$ and half-lengths $h_i$ its largest absolute value is
\begin{equation}\label{eq:steiner}
 \left|\sum_i c_i m_i\right|+\sum_i |c_i|h_i.
\end{equation}
Only the first term is removed by symmetrization.

We can therefore restrict the supremum in \eqref{eq:body} to bodies invariant under all horizontal rotations and reflections. Here are compactness details. Enclose all bodies between two fixed concentric balls. This property persists for all finite simultaneous symmetrizations. Among their limits in the Hausdorff metric, minimize $\sum_i\int_{B_i}|w|^2\,dw$. Compactness follows from the uniform bounds and equicontinuity of the support functions. Hausdorff convergence in this family yields two-sided inclusions by concentric dilates with factors tending to one. It thus gives continuity of the weighted volumes, moments, determinant and each fixed Steiner operation, the last by monotonicity and homogeneity. A nonsymmetric chord family would strictly reduce the moment, by integration of the squared midpoints over the interior of the projection. The minimizing tuple consequently has every horizontal reflection symmetry.

For a radial body normalize the vertical radius to one by a separate dilation. Denote its horizontal radius by $R_i$. A common horizontal dilation preserves \eqref{eq:body}, so we can set $\min_i R_i=1$. In these coordinates
\begin{equation}\label{eq:radbounds}
 (1+r/R_i)^{-1}\le u_i(r)\le \min(1,R_i/r)
 \qquad(r>0).
\end{equation}
Indeed, the body contains the convex hull of its equatorial ball and its poles, and is contained in their product cylinder. At the pole of a slot with minimal radius, and orthogonal equatorial vectors in the other slots, the determinant is $\prod_i R_i$. Consequently, with $\omega=|\st^{n-1}|$,
\begin{equation}\label{eq:compact}
 \frac{\prod_i V_i(B_i)^{a_i}}{\DD(B_1,\ldots,B_m)}
 \le B\prod_i R_i^{-\beta_i},
 \qquad
 B=\prod_i\left[\omega\left(\frac1n+\frac1{d_i-n}\right)\right]^{a_i}.
\end{equation}
The quotient for the unit balls is positive. Every maximizing sequence now has uniformly bounded radii and hence a convergent subsequence with full-dimensional limits. This proves attainment.

The strict inequalities $d_i>n$ are necessary. In fact the common unit-ball profiles $(1+|x|^2)^{-1/2}$ satisfy the determinant bound one by Hadamard's inequality. Truncating to larger and larger balls makes the product of the norms tend to infinity if any $d_i\le n$. The sum condition follows from a common dilation.

\section{Contact bases and affine rigidity}\label{sec:rigid}

The next lemma supplies maximizing bases through prescribed directions. The marginal distribution matters because the other columns have to avoid exceptional sets simultaneously.

\begin{lemma}\label{lem:coupling}
Let $(B_i)$ attain \eqref{eq:body}. Write $\rho_i(\theta)$ for the boundary radius of $B_i$ in direction $\theta\in\st^n$. There is a probability measure on tuples of directions, supported on bases $w_i=\rho_i(\theta_i)\theta_i$ attaining $\DD$, whose $i$th marginal is
\begin{equation}\label{eq:cones}
 d\mu_i(\theta)=\frac{|\theta_{n+1}|^{b_i}\rho_i(\theta)^{d_i}}{2V_i(B_i)}\,d\sigma(\theta).
\end{equation}
In particular, every boundary point of each $B_i$ occurs in a contact basis.
\end{lemma}
\begin{proof}
Take continuous even functions $\varphi_i$ on the sphere. Replacing the radii by $\rho_i\exp(\varepsilon\varphi_i)$ is allowed: the resulting symmetric star bodies correspond to measurable inputs in \eqref{eq:main}. Differentiating the logarithm of the numerator at zero gives $\sum_i\int\varphi_i\,d\mu_i$. The right derivative of the logarithm of the denominator is the maximum of $\sum_i\varphi_i(\theta_i)$ on the original compact set of contacts. To see this, use an original maximizer for the lower bound, and take a convergent subsequence of perturbed maximizers for the upper bound. Thus
\[
 \sum_i\int\varphi_i\,d\mu_i\le \max_{\rm contacts}\sum_i\varphi_i(\theta_i).
\]
The same inequality holds for arbitrary continuous functions by averaging signs independently. The possible tuples of marginals of probabilities on the contact set form a compact convex set in the product weak topology. Separation gives the asserted coupling. Its coordinate projections contain the supports of the marginals, which are the entire spheres.
\end{proof}

\begin{proposition}\label{prop:rigid}
One common linear transformation preserving the last coordinate makes every extremal $B_i$ invariant under the full orthogonal group on the horizontal space.
\end{proposition}
\begin{proof}
Fix a horizontal direction $e$. In the decomposition $w=(y,r)$ with $y\in e^\perp$ and $r$ the component along $e$, write the fibers of $B_i$ as
\[
 m_i(y)-h_i(y)\le r\le m_i(y)+h_i(y).
\]
The upper endpoint is concave and the lower endpoint convex on the projection. Both are locally Lipschitz on its interior. Write $B_i^0$ for their Steiner symmetrals. The symmetrized tuple is again extremal with the same determinant.

\emph{A linear shear on every contact basis.}
Take any contact basis $w_i^0=(y_i,r_i)$ of the symmetrals. Translating its entries to $(y_i,r_i\pm m_i(y_i))$ gives points of the original bodies or of their simultaneous reflections across $e^\perp$. The determinant is affine in the translation parameter and already has maximum absolute value at parameter zero. Its slope must vanish. The matrix with columns $y_i$ has rank $n$, since adjoining the row $(r_i)$ gives a basis. Hence there is a unique linear form $g$ on $e^\perp$ such that
\begin{equation}\label{eq:common}
 m_i(y_i)=g(y_i)\qquad(1\le i\le m).
\end{equation}
Thus the translated basis is obtained by applying the same shear $(y,r)\mapsto(y,r+g(y))$ to every column.

Let $\ell_i$ be the row of the inverse basis matrix dual to $w_i^0$. It supports $B_i^0$ at $w_i^0$ with value one, by replacing a single column in the determinant. The corresponding row of the translated basis is $\ell_i(y,r-g(y))$ and supports $B_i$ at the translated point. If $y_i$ is interior and both endpoint functions are differentiable there, then $r_i=\pm h_i(y_i)$ and $\ell_i(e)\ne0$. In fact a supporting form annihilating $e$ would support the projection at an interior point. The two tangent graph equations therefore imply
\begin{equation}\label{eq:gradient}
 Dm_i(y_i)=g.
\end{equation}
This comparison uses only the regularity of the indicated column.

\emph{Linearity of each midpoint function.}
Every upper endpoint of a symmetral lies in a contact basis by Lemma~\ref{lem:coupling}. Equations \eqref{eq:common} and \eqref{eq:gradient} give
\[
 m_i(y)=Dm_i(y)[y]\quad\text{a.e. in the projection interior}.
\]
Along almost every ray through zero the locally absolutely continuous function $m_i(sy)/s$ thus has zero derivative. Continuity extends positive homogeneity to every ray. The extension to the projection boundary holds as well: the upper endpoint is concave and upper semicontinuous, and the lower one convex and lower semicontinuous. Each therefore converges to its boundary value along a ray from zero.

Choose $e$ so that its radial point on each equatorial section $B_i\cap\{t=0\}$ has a unique supporting hyperplane within that section. Almost every horizontal direction works by differentiability almost everywhere of the homogeneous gauges. Write $y=(x',t)$ and $F_i=m_i+h_i$. Every supergradient of $F_i$ at zero has the same $x'$ component $L_i$, by this choice. In dimension one the component is empty. The one-sided directional derivative of a concave function at an interior point is the minimum of the supergradient values in that direction, by the supporting inequalities and compactness of nearby supergradients. It has the form
\[
 F_i'(0;y)=L_i(x')+\min_{\lambda\in I_i}\lambda t
\]
for a compact interval $I_i$. By central symmetry $2m_i(y)=F_i(y)-F_i(-y)$. Homogeneity now gives
\[
 m_i(y)=\tfrac12\big[F_i'(0;y)-F_i'(0;-y)\big]
       =L_i(x')+\tfrac12(\min I_i+\max I_i)t.
\]
Write this linear form as $g_i$.

\emph{A common shear.}
Use the coupling of Lemma~\ref{lem:coupling} on the symmetrals. Almost surely all chosen points are regular boundary points. Indeed, the gauges are differentiable almost everywhere, and homogeneity and \eqref{eq:cones} transfer this assertion to the boundary directions. At a regular point over the projection boundary the unique supporting form annihilates $e$. Some row $\ell_i$ must have $\ell_i(e)\ne0$ because the matrix is invertible. This column is over the projection interior and has differentiable endpoint, so \eqref{eq:gradient} gives $g=g_i$. For each $j$, \eqref{eq:common} yields $(g_j-g_i)(y_j)=0$. If $g_j\ne g_i$, this puts the direction of the $j$th column in a fixed proper hyperplane, an event of probability zero. Taking the finite union over possible pairs shows that all forms coincide.

It follows that for almost every $e$ the reflection $(y,r)\mapsto(y,2g(y)-r)$ preserves every $B_i$. These maps preserve $t$ and have minus eigenspace spanned by $e$. Endow $\R^{n+1}$ with the inner product whose matrix is the inverse of $\int_{B_1}ww^{\mathsf T}\,dw$. Every linear symmetry of $B_1$ is orthogonal for this inner product by change of variables. Choose horizontal orthonormal coordinates and a vector of last coordinate one orthogonal to the horizontal space. In these common coordinates the maps above are Euclidean horizontal reflections, with a dense set of normal directions. Closure and generation by reflections give all horizontal orthogonal symmetries. The coordinate change has the form $(x,t)\mapsto(A(x-tz),t)$, as required.
\end{proof}

\section{The determinant and the simplex law}\label{sec:radial}

\begin{lemma}\label{lem:radmax}
For $t=(t_1,\ldots,t_m)\in\R^m$, let $M(t)$ be the logarithm of the largest $D(x_1,\ldots,x_m)$ with $|x_i|=e^{t_i}$. Then
\begin{align}
 M(t)
 &=\min_{\lambda\in\R}
 \left[\tfrac12\sum_i\log(e^{2t_i}+e^{2\lambda})-\lambda\right]\label{eq:had}\\
 &=\max_{q\in\Delta}\sum_i\left[(1-q_i)t_i+\tfrac12 H(q_i)\right].
 \label{eq:leg}
\end{align}
Both optimizers are unique, with
\begin{equation}\label{eq:q}
 q_i=\frac1{1+e^{2(t_i-\lambda)}} .
\end{equation}
In particular $M$ is convex, and $0<\partial_iM=1-q_i<1$.
\end{lemma}
\begin{proof}
Hadamard's determinant inequality for the columns $(x_i,e^\lambda)$ gives the upper bound in \eqref{eq:had}. The function of $\lambda$ is strictly convex, and its derivative vanishes exactly when the numbers in \eqref{eq:q} sum to one. Complete the unit row $(\sqrt{q_i})_i$ to an orthogonal matrix with this last row. Multiplying its $i$th column by $(e^{2t_i}+e^{2\lambda})^{1/2}$ produces the prescribed horizontal lengths and common last coordinate. This attains the bound. Finally
\[
 \tfrac12\log(e^{2x}+e^{2y})=\max_{0\le q\le1}
 \big[(1-q)x+qy+\tfrac12H(q)\big].
\]
The maximizing coordinates at the minimizing $\lambda$ already sum to one. This proves \eqref{eq:leg}, and differentiation gives the stated gradient.
\end{proof}

Let $u_i$ be a radial extremizer with the right-hand supremum normalized to one. Put $L_i(t)=-\log u_i(e^t)$ and
\[
 Z_i=\int_{\R} e^{nt-d_iL_i(t)}\,dt,\qquad
 P_i(t)=Z_i^{-1}e^{nt-d_iL_i(t)}.
\]
The function $L_i$ is convex, with slopes in $[0,1]$. Indeed $1/u_i(r)$ is a norm of $(r,1)$ invariant under both coordinate sign changes. It is the supremum of linear forms $Ar+B$ with $A,B\ge0$ on this quadrant. Taking logarithms with $r=e^t$ proves the assertion. The density $P_i$ is continuous and positive. By \eqref{eq:radbounds}, up to a fixed change of scale it is comparable to $e^{nt}$ on the left and $e^{-(d_i-n)t}$ on the right.

Write $T_i$ for the increasing quantile of $P_i(t)\,dt$. Then $T_i'=1/P_i(T_i)$ and
\[
 |T_i(s)|=O(1+|\log(s(1-s))|),\qquad
 T_i'(s)=O\big(1/[s(1-s)]\big).
\]
These estimates follow by integrating the two exponential bounds. The normalization gives
\begin{equation}\label{eq:major}
 \sum_i L_i(t_i)\ge M(t),\qquad
 \log C(d)-\log\omega
 =\sum_i\int_0^1
 \big[a_i\log T_i'(s)+na_i T_i(s)-L_i(T_i(s))\big]\,ds .
\end{equation}
The second identity follows by taking logarithms of $P_i(T_i)T_i'=1$ and using $\sum_i a_i=1$.

\subsection{The upper bound from arbitrary simplex marginals}
Fix any $\pi\in\PP_\beta$ with nonconstant coordinates, and draw $Q$ with law $\pi$. Introduce uniform ranks $S_i$ on $(0,1)$ for which $Q_i=q_i(S_i)$, using independent uniform tie breaking at atoms. Concretely, conditional on $Q_i=q$, choose $S_i$ uniformly in the interval with endpoints $\Pr(Q_i>q)$ and $\Pr(Q_i\ge q)$, interpreting a singleton as a point. In these probabilities the law of $Q_i$ is unconditional. Substituting $t_i=T_i(S_i)$ into \eqref{eq:major} and using \eqref{eq:leg} with $q=Q$ yields
\begin{align}
 \log C(d)-\log\omega
 &\le\sum_i\int_0^1
  \big[a_i\log T_i'+(q_i-\beta_i)T_i-\tfrac12H(q_i)\big]\,ds
 \notag\\
 &=\sum_i\int_0^1
  \big[a_i\log T_i'-K_iT_i'-\tfrac12H(q_i)\big]\,ds
 \le J(\pi).
 \label{eq:dual}
\end{align}
The integration by parts uses $0\le K_i(s)\le\min(s,1-s)$ and the endpoint estimates. The last inequality maximizes $a_i\log v-K_i v$ over $v>0$, with equality only at $v=a_i/K_i$.

\subsection{Attainment of the minimum and recovery of the profiles}
Take the contact coupling in Lemma~\ref{lem:coupling} for a radial extremizer. Change the signs of all columns with negative last coordinate. In the chart $w=u_i(x)(x,1)$ their induced $x$-marginals are $u_i^{d_i}\,dx/\int u_i^{d_i}$. Indeed the weighted volume of a union of rays is calculated by the same Jacobian as in Lemma~\ref{lem:lift}. Thus the logarithms of the horizontal chart radii have densities $P_i$. Write them as $T_i(S_i)$ with uniform ranks, now coupled by the contact law. For these tuples
\[
 \sum_i L_i(T_i(S_i))= M\big((T_i(S_i))_i\big).
\]
Choose $Q_i$ by \eqref{eq:q} at the minimizing $\lambda$. Differentiability of $L_i$ at almost every sampled point and equality in the majorization give
\[
 Q_i=1-L_i'(T_i(S_i))\quad\text{a.s.}
\]
Convexity makes $1-L_i'(T_i(s))$ a decreasing quantile, defined up to null sets. Calling it $q_i(s)$, we have on compact subintervals of $(0,1)$
\[
 \frac{d}{ds}P_i(T_i(s))=n-d_iL_i'(T_i(s))
   =d_i(q_i(s)-\beta_i) \quad\text{a.e.}
\]
The composition is locally absolutely continuous and tends to zero at both ends. Integration gives $\E Q_i=\beta_i$ and $P_i(T_i(s))=d_iK_i(s)>0$. The law of $Q$ therefore belongs to $\PP_\beta$, and every inequality in \eqref{eq:dual} is an equality for this law and the ranks just constructed. This proves \eqref{eq:sharp}.

Now take any minimizing $\pi$ and any normalized radial extremizer. In \eqref{eq:dual} equality forces $T_i'=a_i/K_i$ almost everywhere, hence everywhere by continuity. It also forces $Q$ to attain \eqref{eq:leg} almost surely for the ranks used in that calculation. In particular its coordinates lie strictly between zero and one, and
\[
 T_i(S_i)-\tfrac12\log\frac{1-Q_i}{Q_i}=\lambda
\]
is the same random variable for every $i$. Its lower median, the infimum of the $x$ for which $\Pr(\lambda\le x)\ge1/2$, is finite. Subtracting it from every $T_i$ fixes exactly the common dilation freedom. Equation \eqref{eq:profile} then follows by normalizing $Z_i$ to one with separate scalar factors. As one extremizer exists, these prescriptions from any minimizing law yield that extremizer up to the indicated freedoms. Conversely every radial extremizer is recovered this way, and $K_i=a_i/T_i'$ determines every minimizing marginal uniquely. Proposition~\ref{prop:rigid} gives the full affine classification. A common affine change multiplies both sides of \eqref{eq:main} by the same determinant factor because $\sum_i a_i=1$. This completes the proof of Theorem~\ref{thm:main}.

\subsection{Beta marginals and the Cauchy profile}
\begin{proof}[Proof of Theorem~\ref{thm:beta}]
For the common profile in the theorem the lifts are unit balls, so the determinant supremum is one. In the log-radius density, $Q=(1+e^{2t})^{-1}$ has beta density proportional to $q^{\alpha_i-1}(1-q)^{n/2-1}$. This substitution also gives the norm integral in the theorem. At optimality the preceding contact argument requires these coordinate laws to sum to one under a coupling, since $1-L_i'(t)=(1+e^{2t})^{-1}$.

Conversely take such a coupling. Its means are $\beta_i$. Use the log-radius quantiles of the common profile in the calculation of \eqref{eq:dual}. The quantiles have $T_i'=a_i/K_i$ by the same density derivative, and $T_i=\tfrac12\log((1-q_i)/q_i)$. Thus $\lambda=0$ realizes \eqref{eq:had}, with equality in \eqref{eq:major} for the coupled radii. The logarithm of the ratio furnished by the balls equals $\log\omega+J(\pi)$, an upper bound for $\log C(d)$, proving optimality.

Theorem~\ref{thm:mixability} with $b=n/2$ now gives exactly the condition $\max_i d_i\le2n$, since $\alpha_i/(\alpha_i+b)=\beta_i$ and $\sum_i\beta_i=1$. Outside this range the Cauchy tuple has strictly smaller ratio. The diagonal coupling follows by dividing independent squared standard normals by their sum.

Suppose just one extremizing component is an affine image of a positive multiple of the Cauchy profile. Apply the common affine normalization of Theorem~\ref{thm:main}. The chosen component is radial, so its reciprocal square is a radial positive quadratic polynomial. Hence
$L_i(t)=c_i+\tfrac12\log(1+e^{2(t-c)})$ for some constants $c_i,c$.
The contact identity $Q_i=1-L_i'(T_i(S_i))$ and \eqref{eq:q} force $\lambda=c$ almost surely. The same identity in every slot $j$ gives
\[
 L_j'(t)=1-(1+e^{2(t-c)})^{-1}
\]
almost everywhere, since the sampled log-radius has a positive density on the line. Integrating yields the same Cauchy scale for all slots. This proves the assertion about individual components.
\end{proof}

\subsection{A quantitative comparison with the Cauchy profile}\label{se:gap}

The beta criterion admits a quantitative version. Write $C_{\rm ball}$ for the norm product of the Cauchy profiles in Theorem~\ref{thm:beta}, $q_i^0$ for the decreasing quantiles of their beta variables, and $K_i^0(s)=\int_0^s(q_i^0-\beta_i)$. For $x\in[0,1]$, $0<y<1$, and $z>0$ set
\[
 D(x\Vert y)=x\log(x/y)+(1-x)\log((1-x)/(1-y)),
 \qquad G(z)=z-1-\log z .
\]
We extend $G$ by $G(0)=+\infty$ and use $0\log0=0$. The formula below involves only nonnegative terms and separates the cost of incompatibility of the beta marginals from their individual normalization.

\begin{proposition}\label{prop:gap}
One has
\[
 \log\frac{C(d)}{C_{\rm ball}}=
 \min_{\pi\in\PP_\beta}\sum_i\int_0^1
 \left[\frac12D(q_i(s)\Vert q_i^0(s))
       +a_iG\left(\frac{K_i(s)}{K_i^0(s)}\right)\right]ds .
\]
In particular, if $X_i$ have the prescribed beta laws, then
\[
 \log\frac{C(d)}{C_{\rm ball}}\ge
 \frac1m\min_{\text{couplings of the }X_i}
 \E\left(\sum_i X_i-1\right)^2.
\]
For any distinct $i,j$ and $0<\varepsilon<1/2$ a further lower bound is
\[
 \frac{\varepsilon^2}{m}
 \big[\Pr(X_i>1-\varepsilon)-\Pr(X_j<2\varepsilon)\big].
\]
\end{proposition}
\begin{proof}
Use the quantiles $T_i^0$ of the Cauchy log-radius densities in the argument of \eqref{eq:dual}, keeping the scalar deficit in each step. At every rank,
\[
 \tfrac12\log(1+e^{2T_i^0})-
 (1-q_i)T_i^0-\tfrac12H(q_i)=\tfrac12D(q_i\Vert q_i^0),
 \qquad (T_i^0)'=a_i/K_i^0 .
\]
The loss in replacing $a_i\log v-K_iv$ at $v=(T_i^0)'$ by its maximum is $a_iG(K_i/K_i^0)$. Integration and minimization give the identity, with infinite loss for a constant coordinate. For a minimizing law use the coupled ranks in \eqref{eq:dual} and take $X_i=q_i^0(S_i)$. The bound $D(x\Vert y)\ge2(x-y)^2$ follows from the second derivative in $x$. Cauchy--Schwarz and $\sum_iq_i(S_i)=1$ prove the second assertion. The last follows by testing the event $X_i>1-\varepsilon$, $X_j\ge2\varepsilon$.
\end{proof}

For example, take $n=2$ and $d=(5,5/2,5/2)$. The distribution functions of $X_1$ and $X_2$ on $[0,1]$ are $x^{3/2}$ and $x^{1/4}$. Choosing $i=2$, $j=1$ and $\varepsilon=1/256$ gives
\[
 \log\frac{C(d)}{C_{\rm ball}}\ge
 \frac{\varepsilon^2}{3}\big[\varepsilon/4-(2\varepsilon)^{3/2}\big]>0,
\]
since $1-(1-\varepsilon)^{1/4}\ge\varepsilon/4$.

\subsection{A quadratic stability estimate for the distributions}

For a nonzero tuple let $\mathcal R(u)$ be its norm product divided by the determinant supremum in \eqref{eq:main}. Write $u_i^\#$ for the symmetric decreasing rearrangement about the origin and take $U_i$ from Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:distribution}
For $0<\varepsilon\le1$ suppose $\mathcal R(u)\ge e^{-\varepsilon}C(d)$. There exists one $c\in\R$ such that
\[
 \sum_i \int_{\R^n}\left|
 \frac{u_i^\#(x)^{d_i}}{\norm{u_i}_{d_i}^{d_i}}
 -\frac{e^{-nc}}{\omega}\,U_i(e^{-c}|x|)^{d_i}
 \right|\,dx\le C_d\sqrt{\varepsilon}.
\]
The same conclusion holds with zero right side for an extremizer. Here $C_d$ depends only on the tuple $(d_i)_i$.
\end{theorem}
\begin{proof}
First take the convex majorants from Lemma~\ref{lem:lift}. Their norm ratios to the inputs are between one and $e^\varepsilon$, so their normalized rearranged power densities differ from those of the original inputs in $L^1$ by at most $2(1-e^{-d_i\varepsilon})$. This follows by monotonicity of rearrangement and subtraction of the two integrals before renormalization. Horizontal Steiner symmetrization of the bodies preserves these distributions. Indeed the slice at height $r>0$ is $r\{x:u_i(x)\ge r\}$ for the gauge profile. The radializing limits preserve slice volumes at every interior height by the two-sided inclusions by dilates and continuity of the section volumes there. Hence the radialized gauge profiles are their symmetric decreasing rearrangements, up to null sets. Their ratio is at least $\mathcal R(u)$.

Rescale one radial profile to make the determinant supremum one. This leaves the normalized distributions unchanged. Let $T_i$ be the increasing log-radius quantiles from \eqref{eq:major}. Use a star to denote the quantiles and densities of the fixed optimal profiles. Fix a minimizing simplex law $\pi$ in \eqref{eq:sharp}. Use its coupled ranks $S_i$ and set $Q_i=q_i(S_i)$. For $t_i=T_i(S_i)$ let $Q_i(t)$ be given by \eqref{eq:q}, with the minimizing $\lambda(t)$. The two scalar losses in \eqref{eq:dual} now give
\begin{equation}\label{eq:stabloss}
 \sum_i a_i\int_0^1G(T_i'/T_i^{*\prime})\,ds+
 \tfrac12\E\sum_iD(Q_i\Vert Q_i(t))\le\varepsilon.
\end{equation}
Indeed the loss in the determinant maximization \eqref{eq:leg} equals the displayed sum of binary relative entropies with factor $1/2$, by inserting $\lambda(t)$ and using $\sum Q_i=1$. The remaining loss in $\sum L_i\ge M$ is nonnegative. The logarithmic quantiles of every radialized gauge have the endpoint bounds needed for integration by parts.

For $v>0$ one has $|v-1|\le C(\sqrt{G(v)}+G(v))$ by Taylor expansion near one and comparison away from one. Consequently
\[
 \int_0^1|T_i'/T_i^{*\prime}-1|\,ds\le C_d\sqrt\varepsilon.
\]
Choose $\eta=1/(8m)$. With probability at least $3/4$ all ranks lie in $[\eta,1-\eta]$. On this interval the $q_i$ stay a fixed positive distance from zero and one by monotonicity and their strict bounds almost everywhere. By \eqref{eq:stabloss} we may select a tuple in the interval with $\sum_i |Q_i-Q_i(t)|^2\le4\varepsilon$ for which $Q_i=Q_i(t^*)$, where $t_i^*=T_i^*(S_i)$. For sufficiently small $\varepsilon$, \eqref{eq:q} at the two tuples gives
\[
 |T_i(S_i)-T_i^*(S_i)-c|\le C_d\sqrt\varepsilon,
 \qquad c=\lambda(t)-\lambda(t^*).
\]
The elementary bound $T_i^{*\prime}(s)\le C_d/[s(1-s)]$ now implies
\[
 \int_0^1|T_i(s)-T_i^*(s)-c|\,ds\le C_d\sqrt\varepsilon.
\]
In fact integrate the derivative difference from the selected rank to $s$ and use Fubini. The resulting weights on the left and right of the selected rank are respectively $s$ and $1-s$, which cancel the two endpoint singularities.

Lastly $\log P_i^*$ is Lipschitz since the slopes of $L_i^*$ are in $[0,1]$. Half the $L^1$ distance between the log-radius densities $P_i$ and $P_i^*(\cdot-c)$ equals
\[
 \int_0^1
 \left(1-\frac{T_i'}{T_i^{*\prime}}
 \frac{P_i^*(T_i-c)}{P_i^*(T_i^*)}\right)_+ds .
\]
Use $(1-uv)_+\le(1-u)_++(1-v)_+$ for $u,v>0$ and $(1-v)_+\le|\log v|$. The two integral bounds above give $O_d(\sqrt\varepsilon)$. Radial integration identifies this distance with the distance between normalized power densities in $\R^n$. Increasing the constant covers the remaining $\varepsilon\le1$ by the trivial bound $2m$. Equality follows directly from the affine description in Theorem~\ref{thm:main}.
\end{proof}

\subsection{A converse estimate for the beta marginals}
Write $b=n/2$, $X_i\sim\operatorname{Beta}(\alpha_i,b)$ and
$D_*=\min\E|\sum_i X_i-1|$, where the minimum is over all couplings.

\begin{proposition}\label{prop:betatest}
There is an explicit $A_d$ locally bounded throughout the admissible
range such that
\[
 \frac{D_*^2}{m}\le\log\frac{C(d)}{C_{\rm ball}}\le A_d D_* .
\]
\end{proposition}
\begin{proof}
The lower bound follows from Proposition~\ref{prop:gap}.
Start with an optimal coupling for $D_*$, which exists by compactness.
Put $Y_i=X_i/\sum_j X_j$, so $\sum_i\E|X_i-Y_i|=D_*$.
Redistribute mass between coordinates of $Y$ to restore the means
$\beta_i$. Specifically, remove a fixed fraction
$(\E Y_i-\beta_i)_+/\E Y_i$ of each coordinate and distribute the
removed total in proportion to $(\beta_j-\E Y_j)_+$, doing nothing
if all means already agree. The resulting vector $Q$ belongs to
$\Delta$, has mean $\beta$, and satisfies
\[
 \sum_i\E|Q_i-Y_i|=\sum_i|\E Y_i-\beta_i|\le D_*.
\]
Write $q_i$ for its decreasing quantiles. Then
$\delta_i=\int_0^1 |q_i-q_i^0|$ satisfies $\sum_i\delta_i\le2D_*$
by one-dimensional monotone coupling. Indeed integrating the symmetric
differences of superlevel sets proves that common ranks minimize
expected absolute differences.

Let $\kappa=\min_i 2K_i^0(1/2)>0$ and $t=\min(s,1-s)$.
When $D_*\le\kappa/8$, concavity gives $K_i^0\ge\kappa t$ and
$K_i\ge\kappa t/2$, since $|K_i-K_i^0|\le\min(t,\delta_i)$.
Using $G(z)\le(z-1)^2/z$ gives
\[
 \int_0^1G(K_i/K_i^0)\,ds
 \le \frac{2}{\kappa^2}\int_0^1\min(1,\delta_i^2/t^2)\,ds
 \le \frac{8\delta_i}{\kappa^2}.
\]
For the entropy term let $L$ be the supremum of
$\E[\log(u/X)\mid X<u]$ over $0<u\le1$ and all $X=X_i,1-X_i$.
It is finite. Indeed, for $X\sim\operatorname{Beta}(a,c)$ the
conditional law of $X/u$ has density proportional to
$v^{a-1}(1-uv)^{c-1}$ on $(0,1)$. Comparing the monotone likelihood
ratios as $u$ varies bounds the expectation by the larger of
$1/a$ and $\E[-\log X]$, its two endpoint limits.

On the set $q_i>q_i^0$ the binary relative entropy is at most
\[
 q_i\log(q_i/q_i^0)=\int_{q_i^0}^{q_i}[1+\log(u/q_i^0)]\,du .
\]
For fixed $u$, the ranks with $q_i^0<u<q_i$ form an initial
subinterval of the ranks with $q_i^0<u$. The average of the increasing
function $\log(u/q_i^0)$ on that subinterval is at most $L$.
Use the same argument with complementary variables and reversed ranks
on $q_i<q_i^0$. Thus $\int_0^1D(q_i\Vert q_i^0)\le(1+L)\delta_i$.
Proposition~\ref{prop:gap} gives the upper bound with
$A_d=1+L+16/\kappa^2$ in this range. For $D_*>\kappa/8$ increase
$A_d$ by $8\log(B/C_{\rm ball})/\kappa$, using \eqref{eq:compact}.
All constants are locally bounded, by continuity of the beta laws
and their logarithmic moments.
\end{proof}

\subsection{Nested linear programs for the beta criterion}

For an integer $K\ge1$ let $Y_{i,K}$ have the beta-binomial law obtained by sampling $K$ Bernoulli trials with random success probability $X_i$. Write
\[
  D_K=\min_{\text{couplings}}\E\left|\frac{1}{K}\sum_i Y_{i,K}-1\right|.
\]
Successive tests have a one-sided guarantee.

\begin{proposition}\label{prop:discrete}
We have $D_K\uparrow D_*$ and $0\le D_*-D_K\le C_d/K$. Each $D_K$ is the value of a linear program with $O(m^2 K^2)$ variables and constraints. Thus the Cauchy profiles are extremal exactly when every program has value zero. Any positive value certifies
$\log(C(d)/C_{\rm ball})\ge D_K^2/m$.
\end{proposition}
\begin{proof}
Given any joint counts $y_i$ at level $K+1$, put $s_0=0$, $s_i=\sum_{j\le i}y_j/(K+1)$ and take a single uniform $U\in[0,1)$. Set
\[
  B_i=\lfloor U+s_i\rfloor-\lfloor U+s_{i-1}\rfloor.
\]
Each $B_i$ equals one with probability $y_i/(K+1)$ and zero otherwise. Hence $y_i-B_i$ has the transition law of the count after deleting a uniformly chosen trial. Under the prescribed marginals this produces the correct level-$K$ laws. The total deletion is $\lfloor U+s_m\rfloor$. If $\sum_i y_i=K+1$, exactly one success is removed. If the total is smaller, the remaining total is at most $K$. If it is larger, the remaining total is at least $K$, since $\lceil r/(K+1)\rceil\le r-K$ for integer $r\ge K+1$. Thus taking the absolute value commutes with conditional expectation in
\[
  \E\left[\left.\frac1K\sum_i(y_i-B_i)-1\ \right|\ y\right]
  =\frac{1}{K+1}\sum_i y_i-1.
\]
This gives $D_K\le D_{K+1}$.

The order $1/K$ of the one-dimensional Wasserstein approximation is classical for P\'olya urns \cite{gr}. For completeness we give the estimate for arbitrary positive real shape parameters by an order-statistic argument.

We claim that
\[
 D_*\le D_K+\frac1K\sum_i
 \left(1+2\,\frac{b|\alpha_i-1|+\alpha_i|b-1|}{\alpha_i+b}\right).
\]
Write $F,f$ for the distribution function and density of
$\operatorname{Beta}(a,b)$, and $F_K$ for the distribution function
of the corresponding beta-binomial count divided by $K$. For
$0<t<1$ let $U_t$ be the $(\lfloor Kt\rfloor+1)$st order statistic
of $K$ independent uniforms. Then $F_K(t)=\E F(U_t)$ by conditioning
on the beta variable, and $|\E U_t-t|\le1/K$.
Expanding $F$ at $t$ to first order with integral remainder gives
\[
 \int_0^1 |F_K-F|\le K^{-1}+\int_0^1 |f'(v)|\,A(v)\,dv ,
\]
where
\[
 A(v)=\int_0^v\E(U_t-v)_+\,dt+\int_v^1\E(v-U_t)_+\,dt.
\]
The uniform mixture of the order statistics is uniform. Consequently
\[
 A(v)=\int_v^1(t-\E U_t)\,dt
     =\int_0^v(\E U_t-t)\,dt\le\frac{2v(1-v)}K .
\]
Now $v(1-v)|f'(v)|\le f(v)(|a-1|(1-v)+|b-1|v)$.
This proves the stated error for each marginal, including shapes
below one. The integral of the absolute difference of distribution
functions is the expected absolute error under common ranks, by the
same superlevel-set argument. Attach such ranks to each count of an
optimal discrete coupling, breaking ties uniformly. The triangle
inequality gives the claimed bound for $D_*$.

The reverse estimate $D_K\le D_*+C_d/K$ follows by applying the same common ranks to an optimal continuous coupling. This proves convergence. Monotonicity and Proposition~\ref{prop:betatest} now give the one-sided bounds.

For the finite program use layers $i=0,\ldots,m$ with states $0,\ldots,iK$. Place one unit of flow at the initial state zero. Each edge from state $s$ at layer $i-1$ to state $s+j$ at layer $i$ carries a nonnegative variable, where $0\le j\le K$. Impose conservation at intermediate states. For each $i,j$ prescribe the sum of flows on edges of increment $j$ into layer $i$ to be
\[
 \Pr(Y_{i,K}=j)=\binom{K}{j}
 \frac{(\alpha_i)_j(b)_{K-j}}{(\alpha_i+b)_K},
\]
where $(a)_j$ denotes the rising factorial. Minimize the terminal cost $|s/K-1|$ integrated against the last layer. Every coupling supplies such a flow by its partial sums. Conversely, splitting the flow into paths gives a coupling with exactly that cost. Counting the edges proves the size bound.
\end{proof}

For the example $d=(5,5/2,5/2)$ following Proposition~\ref{prop:gap}, level five already gives a stronger bound. Write $Y_i=Y_{i,5}$ and $S=\sum_iY_i$. Pointwise,
\[
 (S-5)_+\ge \mathbf{1}_{Y_2=5}+\mathbf{1}_{Y_3=5}-\mathbf{1}_{Y_1=0}.
\]
The three events have probabilities $1/21$, $1/21$ and $256/3003$. Since $\E S=5$,
\[
 D_5\ge\frac25\left(\frac2{21}-\frac{256}{3003}\right)
 =\frac4{1001},\qquad
 \log\frac{C(d)}{C_{\rm ball}}\ge\frac{16}{3\cdot1001^2}.
\]

\section{The sharp onset of the Cauchy deficit}\label{sec:onset}

\subsection{A lower bound from the pooled upper tails}
For a fixed $i$, let $y(v)$, $0<v<m-1$, be the decreasing quantile
of the sum of the $m-1$ marginal measures of $X_j$, $j\ne i$,
using Lebesgue measure on $(0,m-1)$ as the rank measure. Write
$x(v)=q_i^0(1-v)$ for $0<v<1$ and $v_i=\Pr(X_i\le1/2)$.

\begin{proposition}\label{prop:pooled}
For every $i$ we have
\[
 \log\frac{C(d)}{C_{\rm ball}}
 \ \ge\ \frac12\int_0^{v_i}
   \left(\sqrt{x(v)}-\sqrt{1-y(v)}\right)_+^2\,dv .
\]
This lower bound is positive whenever $d_i>2n$.
\end{proposition}
\begin{proof}
Take a minimizer in Proposition~\ref{prop:gap}, with marginals $Q_j$.
Write $r$ for the pooled decreasing quantile of the $Q_j$, $j\ne i$.
Then
\[
 \sum_{j\ne i}\int_0^1D(q_j\Vert q_j^0)\,ds
 \ \ge\ \int_0^{m-1}D(r\Vert y)\,dv .
\]
Indeed the only term depending on the pairing is the negative of
the product of the first argument with the log odds of the second.
Sorting both in the same order maximizes the product integral by
layer cake, first for truncated log odds, then by integrability of
the beta logarithms.

For $t>1/2$ the events $Q_j>t$ are disjoint, and each with $j\ne i$
implies $Q_i<1-t$. Thus $r(v)>1/2$ implies
$q_i(1-v)\le1-r(v)$ almost everywhere, by testing rational $t<r(v)$
above $1/2$. Put $w=\min(q_i(1-v),x(v))$.
Replacing $q_i(1-v)$ by $w$ only reduces its entropy cost.
For $v<v_i$ we have $w\le1/2$, so $w+r(v)\le1$ in both cases.

For $x+y>1$, strict convexity puts the minimum of
$D(w\Vert x)+D(r\Vert y)$ over $w+r\le1$ on $w+r=1$.
Minimizing there gives
\[
 -2\log\left(\sqrt{x(1-y)}+\sqrt{(1-x)y}\right)
 \ \ge\ \left(\sqrt{x}-\sqrt{1-y}\right)^2
\]
by $-\log z\ge1-z$. This proves the bound after dropping the
other nonnegative terms. At zero, $x(v)$ and $1-y(v)$ have orders
$v^{1/\alpha_i}$ and $v^{2/n}$, respectively. Thus $d_i>2n$ gives
strict positivity.
\end{proof}

In the example $d=(5,5/2,5/2)$ take $i=1$. For $v=2u$,
$x(v)=(2u)^{2/3}$ and $y(v)=(1-u)^4$. Since
$1-(1-u)^4\le4u$, the bound gives
\[
 \log\frac{C(d)}{C_{\rm ball}}
 \ge\int_0^{1/16}\left((2u)^{1/3}-2\sqrt u\right)^2\,du
 =\frac1{7040}.
\]

\subsection{The sharp lower estimate}

Use the notation of Theorem~\ref{thm:onset} throughout this section. All estimates are uniform in a sufficiently small neighborhood of $d^*$ on the indicated side. In particular the first parameters $\alpha_j$ for $j>1$ range in a compact subinterval of $(0,b)$. Write
\[
 \kappa(a)=\frac1{b\mathrm B(a,b)},\qquad \mu(a)=\frac a{a+b}.
\]
Then $\kappa(a)/\mu(a)=\Gamma(a+b+1)/(b\Gamma(b)\Gamma(a+1))$ is strictly increasing by strict log-convexity of $\Gamma$. At $d^*$ we have $\alpha_1^*=b$ and $\sum_{j>1}\mu(\alpha_j^*)=\mu(b)=1/2$. Hence $D^*<\kappa(b)=K^*$, and $R$ tends to zero faster than any power of $s$.

Let $f_i$ be the density of $X_i\sim\operatorname{Beta}(\alpha_i,b)$. Put
\[
 F(t)=\Pr(X_1\le t),\qquad G_j(t)=\Pr(X_j\ge1-t)\ (j>1),
 \qquad G(t)=\sum_{j>1}G_j(t).
\]
We use
\begin{equation}\label{eq:tailseries}
 F(t)=Kt^{b+s}(1+O(t)),\qquad G_j(t)=D_jt^b(1+O(t)).
\end{equation}
The corresponding derivative estimates follow immediately from the densities, with the same relative errors.

At $v=DR^b u$, $0<u<1$, the two distances from the conflicting endpoints in Proposition~\ref{prop:pooled} are
\[
 x(v)=R X(u)(1+O(R)),\qquad
 1-y(v)=R Y(u)(1+O(R)),\qquad
 X(u)=u^{1/(b+s)},\quad Y(u)=u^{1/b}.
\]
The error is uniform down to zero by \eqref{eq:tailseries}. Since $X\ge Y$ and the squared positive part is Lipschitz on bounded intervals, the proposition yields
\begin{equation}\label{eq:loweronset}
 \log\frac{C(d)}{C_{\rm ball}(d)}
 \ge\frac{D R^{b+1}}2\int_0^1(\sqrt X-\sqrt Y)^2\,du-CR^{b+2}.
\end{equation}
The integral equals
\begin{align*}
 &\frac1{1+1/(b+s)}+\frac1{1+1/b}-
 \frac4{2+1/(b+s)+1/b}\\
 &\qquad=\frac{s^2}{(b+1)(b+s+1)[2b(b+1)+(2b+1)s]}.
\end{align*}

\subsection{Modified marginals at the geometric mean}

At rank $v=DR^b u$ with $0<u<1$ the distances $RX(u)$ and $RY(u)$ point in opposite directions for the sum constraint. We move both toward $R\sqrt{X(u)Y(u)}$. The resulting power of $u$ is the reciprocal of
\[
 a=\frac{2b(b+s)}{2b+s}.
\]
Fix a sufficiently small $\xi>0$ and put $\varepsilon=R^\xi$. The smallness conditions on $\xi$ below involve only constants fixed by a neighborhood of $d^*$. We first specify the new one-dimensional tails, then construct their joint law.

Choose a smooth nonincreasing function $\chi$ on $[0,\infty)$ equal to one up to $3/2$ and zero from $2$ onwards. For $0<t<R$ put
\[
 W(t)=D t^b\max(t/R,R)^{a-b}.
\]
The truncation below $R^2$ keeps its derivative comparable to $t^{b-1}$ since $R^{a-b}=(D/K)^{b/(2b+s)}$ is bounded below. For $0<t<1/3$ put
\begin{equation}\label{eq:newtails}
\begin{aligned}
 \widetilde F(t)&=F(t)+\mathbf1_{\{t<R\}}\big[W(t)-Kt^{b+s}\big]
              +\varepsilon^2t^b\chi(t/R),\\
 \widetilde G_j(t)&=G_j(t)+\frac{D_j}D\mathbf1_{\{t<R\}}\big[W(t)-Dt^b\big].
\end{aligned}
\end{equation}
The bracketed terms vanish at $R$. These prescriptions affect only the lower tail of the first variable and the upper tails of the others, up to distance $2R$ from the indicated endpoint. Their derivatives on that interval are bounded above and below by fixed positive multiples of $t^{b-1}$ almost everywhere, by the derivative estimates after \eqref{eq:tailseries}. The $\varepsilon^2$ term gives a strict margin for fitting all remaining coordinates into the simplex.

Keep the original densities $f_i$ elsewhere, except for smooth corrections on $(1/3,2/3)$. The tail changes preserve mass and alter each mean by $O(R^{b+1})$, since the affected mass is $O(R^b)$ and moves by at most $2R$. A multiple of the difference of two fixed smooth probability densities with distinct means supported on $(1/3,2/3)$ restores each mean, with coefficient $O(R^{b+1})$. Denote the resulting positive densities by $\widetilde f_i$.

\begin{lemma}\label{lem:onsetcost}
If the $\widetilde f_i$ admit a coupling with sum one, the difference between $\log(C(d)/C_{\rm ball}(d))$ and the explicit term in \eqref{eq:onset} is $O(R^{b+1+\omega_0})$ for some $\omega_0>0$.
\end{lemma}
\begin{proof}
The prescribed means ensure that the coupling is a competitor in Proposition~\ref{prop:gap}. We work with distances from the affected endpoint, using invariance of binary relative entropy under complementation. Write $T$ for $F$ or $G_j$, $\widetilde T$ for its modified version, and $d'=D$ or $D_j$, respectively. Write $v=d' R^b u$ for rank. For a sufficiently large fixed $L$ the range $0<u<L$ includes all changed endpoint ranks.

For $q=T^{-1}(v)$ we have $q/R=Q(u)(1+O(R))$ with $Q=X$ or $Y$, using the same power formulas up to $L$. For $p=\widetilde T^{-1}(v)$ we have
\[
 p/R=P(u)+O\big((R+\varepsilon^2)^{1/(b+1)}\big),\qquad
 P(u)=
 \begin{cases}
 \sqrt{X(u)Y(u)},&0<u<1,\\
 Q(u),&1\le u<L.
 \end{cases}
\]
Indeed on fixed bounded intervals of $w\ge0$ the rescaled tail $\widetilde T(Rw)/(d'R^b)$ differs from the inverse of $P$ by $O(R+\varepsilon^2)$, by \eqref{eq:tailseries} and \eqref{eq:newtails}. The truncation below $w=R$ costs $O(R^b)$ there. The inverse power maps are uniformly H\"older continuous with exponent $1/(b+1)$, giving the stated quantile estimate.

For $0\le p\le CR$ and $0<q\le CR$ binary relative entropy has the expansion
\[
 D(p\Vert q)=R\left[\frac pR\log\frac{p/R}{q/R}
                          -\frac pR+\frac qR\right]+O(R^2).
\]
The two-argument notation distinguishes the entropy from the tail coefficient $D$. Substituting $P,Q$ in the bracket costs $O(R^{\omega_0})$ after integration in $u$, for some $\omega_0>0$. This follows from the $1/2$-H\"older continuity of $x\log x$ on bounded intervals and the uniform bound $\int_0^L|\log Q(u)|\,du\le C$. The expressions vanish for $u\ge1$, while for $0<u<1$ their sum is
\[
 P\log(P/X)-P+X+P\log(P/Y)-P+Y=(\sqrt X-\sqrt Y)^2.
\]
Since $\sum_{j>1}D_j=D$, the factor $1/2$ in Proposition~\ref{prop:gap} gives exactly the integral in \eqref{eq:loweronset}. The interior correction costs $O(R^{2b+2})$ in entropy since both quantiles there stay in a fixed compact subinterval and differ by $O(R^{b+1})$.

At rank $v$ put $t=\min(v,1-v)$. The original primitives $K_i$ of the beta laws are at least $ct$ by concavity and the positive midpoint values, uniformly by continuity. The difference between the two primitives is bounded by $C\min(Rt,R^{b+1})$. Indeed the quantiles differ by $O(R)$ everywhere and have integrated absolute difference $O(R^{b+1})$, and the means coincide. The scalar loss $G$ of Proposition~\ref{prop:gap} satisfies $G(1+y)=O(y^2)$ near zero. The remaining cost is therefore bounded by
\[
 C\int_0^{1/2}\min(R^2,R^{2b+2}/t^2)\,dt=O(R^{b+2}).
\]
This proves the lemma after decreasing $\omega_0$ if necessary.
\end{proof}

\subsection{Density bounds for a critical coupling}

We construct the coupling required by Lemma~\ref{lem:onsetcost}. Number the unique largest slot first. Keep $b=n/2$, $m=n+1$,
$\alpha_i=(d_i-n)/2$ and $\beta_i=\alpha_i/(\alpha_i+b)$.
Choose a nearby critical tuple by taking $\beta_1^0=1/2$ and
$\beta_i^0=\beta_i/[2(1-\beta_1)]$ for $i\ge2$.
Set $a_i'=b\beta_i^0/(1-\beta_i^0)$ and $p_i=a_i'/b$.
Thus $p_1=1$, the other $p_i$ vary in a compact subinterval
of $(0,1)$, and $|a_i'-\alpha_i|\le Cs$.
All constants below may be chosen uniformly in this neighborhood.
Lebesgue measure on the simplex is taken in any $m-1$ coordinates.

\begin{lemma}\label{lem:face}
The critical coupling $\nu$ constructed in Lemma~\ref{lem:rotation}
dominates Lebesgue measure with the following densities, for each
fixed sufficiently small $a>0$ and some $c_a>0$.
\begin{enumerate}
\item On $\min_l x_l\ge a$ the density is $c_a$.
\item Near any vertex $j$, write $r=1-x_j$. For $0<r<c_a$ and
$x_l\ge ar$ for $l\ne j$, the density is $c_a r^{b-m+1}$.
\item Near any face $i\ne1$, for $0<x_i<c_a$ and $x_l\ge a$
for $l\ne i$, the density is $c_a x_i^{a_i'-1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the original time variable of the process, so a hold of length
$t$ consumes mass $l=R(1-e^{-t/b})$ out of the remaining mass $R$.
The inverse derivative is $b/(R-l)$. Write $W^{(k)}$ for the
discounted vector started upon entering ordinary state $k\ne1$.
All insertions are positive, since $p_1=1$. For any prescribed
ordinary pair $k,l$, the joint law $G_{kl}(dt)$ of inserted time
and next state dominates
$c e^{-t}\min(t,1)\,dt$ and is at most $e^{-t}\,dt$.
The lower bound follows by retaining $h_l pp_l L_l/r$ in the
positive expansion of \eqref{eq:kernelP}, whose density is
$h_l pp_l e^{-t}(1-e^{-\ell_l t})/\ell_l$.

Every $W^{(k)}$ dominates a positive density on compact subsets
of the simplex interior. Visit all ordinary states in a fixed order
starting at $k$, inserting state one between successive visits.
At entry to the last ordinary state $j$, the fresh vector $W^{(j)}$
has $W_j^{(j)}\ge1-a/8$ with probability at least $(a/8)^b$, by
its first hold. Choose the inserted masses after the first in
$[a/(16m),a/(8m)]$. Given those masses and $W=W^{(j)}$ as above,
the $m-1$ other masses realize each target with $\min x_l\ge a$.
Indeed the final residual mass is $y=x_j/W_j$ and the preceding
mass of each other label $l$ is $x_l-yW_l$, subtracting the fixed
extra insertions for label one. All free masses exceed $a/2$,
and $y\ge a$. The affine map to the coordinates omitting $j$
has absolute determinant $W_j$. All preceding hold lengths lie
in a compact subinterval of $(0,\infty)$, so the joint law of their
masses has a positive lower density bound. This proves the assertion.
The same interior bound holds for the law just after a departure
from any ordinary state, by taking the first insertion mass in
$[a/8,a/4]$ and then applying the bound just proved.

At a large observation time $T$, the event of being in any fixed
ordinary state $j$ has probability bounded below, and the residual
hold is an independent exponential by memorylessness. This gives
the first assertion. It also gives a component of the law of the form
\[
 x=(1-u)e_j+uW,\qquad 0<u<1/2,
\]
with mixing measure dominating $c u^{b-1}du$ times an interior
lower bound for $W$, by setting $u=e^{-t/b}$ and using the fresh
law after departure. For $j=1$, require an ordinary state at $T-1$,
departure after a time in $[1/4,1/2]$, and a visit to state one
lasting until $T+t$ with fixed destination $k$. The bound on
$G_{lk}$ gives the same estimate for large $t$, now with
$W=W^{(k)}$. For $2r<u<3r$ the inverse image $W$ stays in a
fixed compact interior set. Integrating $c u^{b-1}u^{-(m-1)}$
over this interval proves the second assertion.

Fix an ordinary $i$. From ordinary $k\ne i$ let $L^{(k)}$ be the
time of first entrance to $i$, and put $L^{(i)}=0$.
Write $U(t)=\sum_{k\ne1,i}\Pr(L^{(k)}>t)$.
The return transform in Lemma~\ref{lem:rotation} gives
\[
 e^{-p_i t}=\sum_{k\ne1}\int_0^\infty
      \Pr(L^{(k)}>t-v)\,G_{ik}(dv).
\]
Since every destination has positive probability bounded below,
$U(t)\le C e^{-p_i t}$ for $t\ge0$. Conversely apply the identity
at $t+A$. The contribution of $v>A$ is at most
$C e^{-p_i(t+A)}e^{-(1-p_i)A}$ by the upper bound just proved,
the row law, and the uniform bound $p_i<1$. Choosing $A$ large,
the contribution of $v\le A$ is at least half the total and at
most $U(t)$. Hence $U(t)\ge c e^{-p_i t}$.
Subtracting the upper bound at $t+B$ for sufficiently large fixed
$B$, and requiring the fresh vector upon entrance to $i$ to have
$i$th coordinate at least $1/2$, gives some fixed $0<\lambda<1$
such that
\[
 \sum_{k\ne1,i}\Pr\{\lambda z\le W_i^{(k)}\le z\}
 \ge c z^{a_i'}\qquad(0<z<1).
\]
Here $z=e^{-t/b}$, and the fresh-vector event has probability at
least $2^{-b}$ by the first hold.

To prove the third assertion, visit all ordinary states other than
$i$ in any order, with one insertion after each, then enter a fixed
$k\ne1,i$ and use $W=W^{(k)}$. The repeated label is allowed.
There are $m-2$ ordinary holds and $m-2$ insertions before this
last entrance. Restrict the extra insertions after the first as
in the interior argument. For a target point $x$ as in the third
assertion, restrict $W_i$ to $[\lambda z,z]$ with
$z=8x_i/(a\lambda)<1$. Now the residual mass $y=x_i/W_i$ lies
in $[a\lambda/8,a/8]$. All free masses exceed $a/2$, exactly as
before, while the absolute determinant is now $W_i$. Thus the
density is bounded below by a constant times
\[
 \sum_{k\ne1,i}
 \int_{\lambda z\le W_i^{(k)}\le z}
          \frac{d\Pr}{W_i^{(k)}}
 \ \ge\ c z^{a_i'-1}.
\]
The restrictions on $W_i$ are imposed in the inverse density
formula, after conditioning on the fresh vector. The bounds persist
in the weak limit as $T\to\infty$ by testing against nonnegative
continuous functions.
\end{proof}

\subsection{Angular measures at ordinary vertices}

For the critical parameters just defined, let $f_i^0$ be the densities of $\operatorname{Beta}(a_i',b)$, and $F^0,G_j^0,G^0$ their tails in the notation of \eqref{eq:tailseries}. Around each ordinary vertex $j>1$ use coordinates
\[
 r=1-x_j,\qquad w_l=x_l/r \quad(l\ne j).
\]
We need to use almost the entire leading angular measure, since discarding a fixed fraction would alter the scale $R$ exponentially.

\begin{lemma}\label{lem:angle}
There is a fixed $P>2$ such that, for $\tau=\varepsilon^P$, the critical coupling $\nu$ dominates the sum over $j>1$ of the measures
\begin{equation}\label{eq:angular}
 b r^{b-1}\mathbf{1}_{(0,\tau)}(r)\,dr\,\Gamma_j(dw)
\end{equation}
in the respective vertex coordinates. The measures $\Gamma_j$ are supported where all $w_l\ge\tau$. They satisfy
\[
 \Gamma_j(1)=\kappa(a_j')+o(\varepsilon^2),\qquad
 \sum_{j>1}\int w_1^{-b}\,d\Gamma_j=\kappa(b)+o(\varepsilon^2),
\]
where $\Gamma_j(1)$ denotes total mass. Each of the regions $w_1<1/2$ and $w_1>1/2$ has mass bounded below by a fixed positive constant.
\end{lemma}
\begin{proof}
Let $W[j]$ be the fresh discounted vector after departure from ordinary state $j$. By considering the disjoint events that the observation time lies in each ordinary state and using memorylessness, $\nu$ dominates the sum of the laws
\[
 \beta_j^0\,\operatorname{Law}((1-u)e_j+u W[j]),\qquad
 u\sim\operatorname{Beta}(b,1)
\]
with $u$ independent of $W[j]$. This statement follows first at finite observation time with the actual state probabilities, which tend to $\beta_j^0$.

We have
\[
 W[j]_1\sim\operatorname{Beta}(b+1,b),\qquad
 W[j]_j\sim\operatorname{Beta}(a_j',b+1).
\]
Indeed the first indicator starts present and the second absent, since the critical process always inserts a visit to state one. In the ordered moment calculation of Lemma~\ref{lem:rotation}, for initial indicator $e\in\{0,1\}$ the first factor $\beta_i^0$ is replaced in the $k$th moment by $\beta_i^0+(e-\beta_i^0)k/(k+a_i'+b)$. This gives the two asserted laws.

Put $V=W[j]$ and, for $l\ne j$, $w_l=V_l/(1-V_j)$. Use as $\Gamma_j$ the image under $V\mapsto w$ of the measure
\[
 \beta_j^0(1-V_j)^{-b}\mathbf{1}_{\{\min_{l\ne j} V_l\ge\tau\}}\,
 d\Pr(V).
\]
Changing variables $r=u(1-V_j)$ gives \eqref{eq:angular}. Without the truncation, beta integration gives
\[
 \beta_j^0\E (1-V_j)^{-b}=\kappa(a_j'),\qquad
 \beta_j^0\E V_1^{-b}=2\beta_j^0\kappa(b).
\]
These are the mass and the negative angular moment, respectively. The latter sum to $\kappa(b)$.

The discarded part has a power bound uniform in the parameters. For any ordinary $l$ the bound
$\Pr(W_l^{(k)}<t)\le Ct^{a_l'}$ follows from $\nu\ge\beta_k^0\operatorname{Law}(W^{(k)})$ and its $l$th beta marginal. Decompose $V_l$ at the end of the inserted visit of duration $v$. It equals $e^{-v/b}W_l^{(k)}$ with a fresh vector at the destination $k$. Consequently
\[
 \Pr(V_l<t)\le t^{b/2}+\sum_{k>1}\Pr(W_l^{(k)}<\sqrt t)
 \le C t^{\zeta_0}
\]
for some uniform $\zeta_0>0$. The beta law of $V_1$ gives the same type of estimate. Both weights above are bounded by $V_1^{-b}$, whose moment of order $1+1/(2b)$ is finite. H\"older's inequality gives a bound $O(\tau^{\zeta_1})$ for some $\zeta_1>0$ on both losses. Choose $P>2$ with $P\zeta_1>2$. Finally the interior domination for $W[j]$ proved in Lemma~\ref{lem:face} supplies fixed positive masses on both sides of $w_1=1/2$, since $m\ge3$.
\end{proof}

\subsection{Coupling the corrected tails}

We replace a part of the critical law near the ordinary vertices. For the pooled radius $r$ and the first coordinate $x_1$ the only geometric restriction is $x_1\le r$. We arrange a small strict margin in this inequality. It lets us control the other coordinates even when there is just one of them left.

Let $\tau=\varepsilon^P$ be as in Lemma~\ref{lem:angle}. Choose $r_0=\varepsilon^M$ with fixed $M$ sufficiently large that
\begin{equation}\label{eq:cutoff}
 r_0=o(\tau^2),\qquad
 \tau^{-b-1}r_0^{\,b-\max_{l>1}a_l'}=o(1).
\end{equation}
Fix $P,M$ before choosing $\xi$ and require $\xi(P+M)<1/2$. Then $R=o(\tau r_0)$, and $r_0=o(\varepsilon^2)$. Set $\lambda=r_0/8$. In \eqref{eq:angular} restrict the radii to $0<r<r_0$ and multiply by $\rho(r)$ equal to one for $r<\lambda/4$ and $1/2$ otherwise. Call this measure $\nu_-$, summed over the ordinary vertices. Thus $\nu-\nu_-$ is nonnegative and dominates $\nu/2$ outside the sets $1-x_j<\lambda/4$, $j>1$.

Let $A_j^0(t)$ denote the mass of radii at most $t$ in the part of $\nu_-$ at vertex $j$, and $B^0(t)$ the mass where $x_1\le t$ in all of $\nu_-$. These are cumulative masses without normalization. With $I(t)=\int_0^{\min(t,r_0)} b r^{b-1}\rho(r)\,dr$, we have
\[
 A_j^0(t)=I(t)\Gamma_j(1),\qquad
 B^0(t)=\sum_{j>1}\int I(t/w_1)\,d\Gamma_j(w).
\]
Choose a smooth cutoff $\zeta$ on $[0,\infty)$ equal to one up to $1/2$ and zero from one onwards, with values in $[0,1]$. Define
\begin{align}
 A_j(t)&=A_j^0(t)+\zeta(t/\lambda)(\widetilde G_j(t)-G_j^0(t)),\label{eq:adjrad}\\
 B(t)&=B^0(t)+\zeta(t/\lambda)(\widetilde F(t)-F^0(t)),\qquad
 A(t)=\sum_{j>1}A_j(t).\label{eq:adjfirst}
\end{align}
We claim these are cumulative masses with $A(r_0)=B(r_0)$, and, almost everywhere on $(0,r_0)$,
\begin{equation}\label{eq:adjest}
 ct^{b-1}\le A_j'(t)\le Ct^{b-1},\qquad
 0\le B'(t)\le Ct^{b-1}.
\end{equation}
Moreover, for $\eta=\tau/4$ we have
\begin{equation}\label{eq:margin}
 B((1-\eta)t)\ge A(t)\qquad(0<t<r_0).
\end{equation}

First consider $t\le\tau\lambda/4$. On the angular support $t/w_1\le\lambda/4$. Lemma~\ref{lem:angle} and the critical beta expansions therefore give
\[
 A_j(t)=\widetilde G_j(t)+o(\varepsilon^2)t^b,\qquad
 B(t)=\widetilde F(t)+o(\varepsilon^2)t^b ,
\]
with derivative errors $o(\varepsilon^2)t^{b-1}$. These derivative bounds follow directly by differentiating $I(t)=t^b$ on this range and using $r_0=o(\varepsilon^2)$. By \eqref{eq:newtails} and \eqref{eq:tailseries}, the derivatives of all the indicated tilded tails are comparable to $t^{b-1}$ here. For the first tail on $2R\le t\le\tau\lambda/4$ this uses $t^s\ge R^s=D/K$. Furthermore
\[
 \widetilde F(t)-\sum_{j>1}\widetilde G_j(t)\ge c\varepsilon^2t^b .
\]
Below $R$ the common terms $W(t)$ cancel in \eqref{eq:newtails}, leaving the extra term $\varepsilon^2 t^b$ and errors $O(t^{b+1})$. From $R$ to $3R/2$ the leading power difference is nonnegative and the extra term is unchanged. From $3R/2$ onwards, $F(t)/G(t)=(t/R)^s(1+O(t))\ge1+cs$, since $\tau\lambda=o(s)$. This proves \eqref{eq:adjest} and \eqref{eq:margin} in the first range since $\eta=o(\varepsilon^2)$.

On $\tau\lambda/4\le t\le2\lambda$, put $\rho_*=(P+M)\xi$. Each correction in \eqref{eq:adjrad}--\eqref{eq:adjfirst} is $O(s+\rho_*)t^b$, with derivative $O(s+\rho_*)t^{b-1}$. Indeed the parameters differ by $O(s)$ and
$s|\log t|\le C(s+\rho_*)$, since $s|\log R|=\log(K/D)$ is bounded. This gives the derivative comparison from the beta densities, the cumulative comparison by \eqref{eq:tailseries} and its critical counterpart, and the same bounds after including the cutoff. The original $B^0$ has derivative at most $Ct^{b-1}$ by the negative angular moment. It is bounded below by $ct^{b-1}$ in this range by restricting to $w_1>1/2$ in a fixed interior set. Also $B^0(t)-\sum A_j^0(t)\ge ct^b$, by taking $t<r<2t$ and $w_1<1/2$. These fixed bounds persist by choosing $\xi$ sufficiently small and then $s$ sufficiently small. This proves both claims in the second range. Finally, for $t>2\lambda$ all the relevant corrections vanish and $w_1\le1-\tau$ on the original angular support. This proves the remaining claims, including equality of total masses.

Use the common rank of $A$ and $B$ to match $r$ to $x_1$, with the following randomization. Partition $(0,r_0]$ into successive intervals with upper endpoints $r_0(1+\eta/4)^{-k}$ for $k=0,1,\dots$. On the rank interval corresponding under $A$ to each such interval, couple two copies of Lebesgue measure by their normalized product, so each marginal is Lebesgue measure on that interval. Apply $A^{-1}$ to the first rank and $B^{-1}$ to the second, using generalized inverses. By \eqref{eq:margin} the matched coordinates obey
\[
 x_1\le(1-\eta)(1+\eta/4)r\le(1-\eta/2)r .
\]
The joint density is at most $C\eta^{-1}r^{b-2}$. Indeed it is the product of the marginal densities divided by the mass of the rank interval, which is at least $c\eta r^b$ by \eqref{eq:adjest}, and $b\ge1$.

Given $r$, select vertex $j$ with probabilities $A_j'(r)/A'(r)$ independently of $x_1$, and set $x_j=1-r$. Divide the remaining mass $r-x_1$ among the $m-2$ other coordinates using a fixed smooth probability density supported on a compact interior subset of their simplex of proportions. For $m=3$ give it all to the remaining coordinate. The resulting measure $\nu_+$ has the required cumulative masses $A_j,B$.

For a slot $l\ne1,j$ its share $y=x_l$ satisfies $c\eta r\le y\le r$. When $m=3$, the density in $(r,y)$ is bounded by the joint density estimate above since $y=r-x_1$. For $m>3$ the conditional density of $y$ is bounded by $C/(r-x_1)$. For fixed $r,y$ its support requires $y\le r-x_1\le Cy$, so integrating against the joint density gives the same bound $C\eta^{-1}r^{b-2}$. Integrating in $r$ from $y$ to $Cy/\eta$, using $r^{b-2}\le r^{b-1}/y$, gives at most $C\eta^{-b-1}y^{b-1}$. The corresponding contribution of $\nu_-$ is at most $C\tau^{-b}y^{b-1}$ by $w_l\ge\tau$. Both vanish above $r_0$. By \eqref{eq:cutoff} they are $o(1)y^{a_l'-1}$ uniformly. This bounds all changes to ordinary lower tails.

\subsection{Restoring all marginals on the simplex}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:onset}]
Put $\nu'=\nu-\nu_-+\nu_+$. This is a probability measure on the simplex. Let $g_i$ denote its marginal densities and $h_i^0=\widetilde f_i-g_i$. By construction each $h_i^0$ has integral zero and first moment $z_i$ with $\sum_i z_i=0$. For later use we record the bounds on these remainders.

On any compact subinterval of $(0,1)$, $h_i^0=O(s)$ uniformly. Near the endpoint one of an ordinary slot $j>1$, $h_j^0(1-t)$ is zero for $t<\lambda/2$ and is bounded by $C(s+\rho_*)t^{b-1}$ in absolute value for larger $t$ in a fixed endpoint neighborhood. This follows from \eqref{eq:adjrad}, the cutoff derivative bound and the $O(s)$ parameter change. The same conclusions hold for $h_1^0(t)$ near zero by \eqref{eq:adjfirst}. Near one we have $|h_1^0(1-t)|\le Cs t^{b-1}$ since the vertex replacements do not meet that region.

The ordinary lower endpoints require a one-sided bound. Since $\alpha_j<a_j'$ for $j>1$, the ratio $f_j(t)/f_j^0(t)$ is bounded below by $1-Cs$ near zero, even for arbitrarily small $t$. Differentiating the beta density in its first parameter and using the bound on the changes of the ordinary lower tails gives
\begin{equation}\label{eq:lowerface}
 -o(1)t^{a_j'-1}\le h_j^0(t),\qquad
 |h_j^0(t)|\le o(1)t^{a_j'-1}
   +Cs(1+|\log t|)t^{\alpha_j-1}.
\end{equation}
The small factors are uniform. These bounds also give $z_i=o(1)$ by dominated convergence, since the remainders tend to zero on compact subintervals and the powers admit uniform integrable majorants.

Choose a smooth probability density $\psi$ compactly supported in the interior of the simplex and let $\psi_i$ be its marginal densities. Since $z$ is tangent to the simplex, the signed density $-\partial_z\psi$ has $i$th marginal $-z_i\psi_i'$. Thus $h_i=h_i^0+z_i\psi_i'$ has zero mass and first moment. Its second primitive is
\[
 U_i(t)=\int_0^t(t-u)h_i(u)\,du
       =\int_t^1(u-t)h_i(u)\,du .
\]
In particular both $U_i$ and $U_i'$ vanish at the two endpoints. We construct a signed density $B_i$ with marginal $U_i$ in slot $i$. Ordinarily set
\[
 B_i(x)=U_i(x_i)(1-x_i)^{-(m-2)}
 \phi_i\big((x_l/(1-x_i))_{l\ne i}\big),
\]
where $\phi_i$ is a smooth probability density compactly supported in the interior of the smaller simplex. For $i=1$ and $x_1\le1/(8m)$ use instead
\[
 B_1(x)=U_1(x_1)x_1^{-(m-2)}
 \phi(x_3/x_1,\ldots,x_m/x_1)
\]
with a smooth probability density $\phi$ compactly supported in $(1,2)^{m-2}$. Use the original formula from $x_1=1/(4m)$ onwards and interpolate by a smooth cutoff depending only on $x_1$. Both prescriptions have the claimed marginal by change of variables. The second one places the small values of $x_1$ near vertex two, where the available density has the required order.

Choose two distinct indices $j,k$ different from $i$, and form the weak derivative
\[
 V_i=\partial_{e_i-e_j}\partial_{e_i-e_k} B_i .
\]
Integrating against a function of one coordinate, we see that $V_i$ has marginal $h_i$ in slot $i$ and zero in every other slot. Indeed the two directional derivatives both act as the ordinary derivative on a test function of $x_i$, while at least one annihilates a test function of any other coordinate.

We verify that these derivatives have integrable densities and their negative parts are bounded by $(C\rho_*+o(1))\nu'$. On compact interior sets all terms are $o(1)$ and we use Lemma~\ref{lem:face}. Near $x_i=1$ write $t=1-x_i$. For $q=0,1,2$ we have $|U_i^{(q)}(1-t)|\le (C\rho_*+o(1))t^{b+1-q}$. By the product rule,
\[
 |V_i|\le (C\rho_*+o(1))t^{b-m+1}.
\]
All other coordinates are comparable to $t$ on the support. The vertex bound of Lemma~\ref{lem:face} applies, and at ordinary vertices these terms vanish for $t<\lambda/2$. For the modified formula at $x_1=t$ near zero the same estimates hold. Here $1-x_2$ and all coordinates other than the second are comparable to $t$, and $1-x_2\ge t\ge\lambda/2$ wherever the term is nonzero. Thus in all these regions the needed part of $\nu$ is retained in $\nu'$, since only the regions $1-x_j<\lambda/4$, $j>1$, can lose more than half their mass.

Finally, near $x_i=t=0$ for $i>1$ the coefficient $B_i/U_i$ in the defining formula, understood as the displayed smooth factor, is nonnegative with bounded derivatives. The two derivatives acting on $U_i$ give $h_i$ times that factor. Its negative part is bounded by $o(1)t^{a_i'-1}$ by \eqref{eq:lowerface}. The remaining terms have absolute value at most $C(|U_i|+|U_i'|)=o(1)t^{a_i'-1}$ by integration of the same estimate, using $a_i'-\alpha_i=O(s)$ and the boundedness of $t^{1/2}(1+|\log t|)$. Every other coordinate is bounded below here, so the ordinary face bound applies. All derivative calculations are valid after extension by zero in the affine hyperplane. Indeed at an ordinary face $U_i,U_i'$ have zero traces. At a vertex the integrated magnitudes of $B_i$ and its first derivatives over a section at distance comparable to $t$ are $O(t^{b+1})$ and $O(t^b)$, respectively. Thus no boundary terms occur.

With $P,M$ fixed we may choose $\xi$ small enough that the sum of the $C\rho_*$ terms is less than $1/2$. It follows that
\[
 \nu'+\left(-\partial_z\psi+\sum_i V_i\right)dx
\]
is a nonnegative measure for all sufficiently small $s$. Its marginals are exactly $\widetilde f_i$. Lemma~\ref{lem:onsetcost} proves \eqref{eq:onset}. Taking logarithms gives the last limit in Theorem~\ref{thm:onset}.
\end{proof}

\subsection{The two scales of the extremizing profiles}
Let $U_i$ have the median normalization of Theorem~\ref{thm:main}
and use their continuous positive representatives. The error term
in Theorem~\ref{thm:onset} also determines where these functions
first depart from the common Cauchy profile.

\begin{theorem}\label{thm:onsetprofiles}
In the setting of Theorem~\ref{thm:onset} put
\[
 a=\frac{2b(b+s)}{2b+s},\quad
 y_1=\min\{1,(Rr^2)^{-1}\},\qquad
 y_j=\min\{1,r^2/R\}\quad (j>1).
\]
Write $H_i(r)=\log[U_i(0)/(\sqrt{1+r^2}\,U_i(r))]$.
For some $\rho>0$ the following expansions hold uniformly for
$0<r<\infty$.
\begin{align*}
 H_1(r)
 &=\frac R2\left[1-y_1-\frac{a}{b+s}
            \big(1-y_1^{(b+s)/a}\big)\right]+O(R^{1+\rho}),\\
 H_j(r)
 &=\frac R2\left[\frac ab\,y_j^{b/a}-y_j\right]
                   +O(R^{1+\rho})\qquad(j>1).
\end{align*}
In particular the limits at infinity are the same for every slot,
with
\[
 H_i(+\infty)=\frac{sR}{2(2b+s)}+O(R^{1+\rho}).
\]
\end{theorem}

\begin{proof}
The proof first separates the cost of each individual marginal.
Use the increasing quantiles $p_i$ of the distances from the
affected endpoints, that is, for the minimizing law in
Proposition~\ref{prop:gap} put
\[
 p_1(v)=q_1(1-v),\qquad p_j(v)=1-q_j(v)\quad(j>1).
\]
For the beta laws the corresponding quantiles are
$p_1^0=F^{-1}$ and $p_j^0=G_j^{-1}$. Let
$x(v)=F^{-1}(v)$, $y(v)=G^{-1}(v)$ and let
$\ell(t)=\log(t/(1-t))$. Put $V=DR^b$.
For $0<v<2V$ define
\[
 A(v)=\tfrac12\big(\ell(x(v))-\ell(y(v))\big)_+,\qquad
 \Theta(v)=\ell^{-1}\big((\ell(x(v))+\ell(y(v)))/2\big),
\]
and take $A=0$ beyond $2V$. Then $A$ is nonincreasing since the
derivatives of $\ell(x),\ell(y)$ with respect to $\log v$ on this
interval are $1/(b+s)+O(R)$ and $1/b+O(R)$ respectively, by
\eqref{eq:tailseries}. Also $x(2V)<y(2V)$ since $R=o(s)$. Define comparison quantiles $p_i^*$ by
\[
 \ell(p_1^*(v))=\ell(x(v))-A(v),\qquad
 \ell(p_j^*(w))=\ell(p_j^0(w))+A(G(p_j^0(w))).
\]
On ranks where $A>0$, the first quantile and the pooled ordinary
quantile are both $\Theta$. Outside this range the original quantiles
are unchanged. Indeed, on ordinary slots the same increasing
map is applied to every original distance $z$. This map is
$\Theta(G(z))$ on the initial interval where $A(G(z))>0$
and the identity thereafter, with matching values at the join.
The first slot has the same monotonicity in its own rank.

For $z,t,p$ in $(0,1)$ we have the identity
\[
 D(p\Vert t)=D(z\Vert t)+D(p\Vert z)
                  +(\ell(z)-\ell(t))(p-z).
\]
Apply it with $t=p_i^0$, $z=p_i^*$, $p=p_i$ and integrate over
the individual ranks. The sum of the last terms is nonnegative.
Indeed $A(G(p_j^0(w)))$ over the disjoint union of ordinary slots
has the distribution of $A(v)$ for Lebesgue measure on $(0,m-1)$.
Pairing it with $p_j(w)$ costs at least the integral of $A$ times
the increasing pooled quantile $p_{\rm pool}$, by layer cake.
The comparison terms cancel at every rank where $A>0$, so the
remaining lower bound is
\[
 \int_0^{2V} A(v)\big(p_{\rm pool}(v)-p_1(v)\big)\,dv\ \ge\ 0 .
\]
For the last sign, $p_1(v)<1/2$ in this range for all sufficiently
small $s$, since $\int D(p_1\Vert x)\to0$ and $x$ is uniformly
below $1/2$ on a fixed interval of small positive ranks.
The disjoint upper tails from Proposition~\ref{prop:pooled}
give $p_{\rm pool}\ge p_1$ whenever $p_{\rm pool}<1/2$.

The comparison costs, with factor $1/2$, give at least the lower
estimate from Proposition~\ref{prop:pooled} restricted to $v<V$,
because the common value $\Theta$ minimizes the paired entropy on the
constraint of equal arguments. The uniform expansions used in
Theorem~\ref{thm:onset} show that this restricted lower bound is
the main term there up to $O(R^{b+2})$. We obtain some $\gamma>0$,
which we may take smaller than one, such that
\begin{equation}\label{eq:individualcost}
 \sum_i\int_0^1 D(p_i\Vert p_i^*)\,dv
                  \le C R^{b+1+\gamma}.
\end{equation}

We need a weighted version of \eqref{eq:individualcost}. For some
$\rho>0$, decreasing it as needed below, we have
\begin{equation}\label{eq:qweighted}
 \int_0^1\frac{|p_i-p_i^*|}{v(1-v)}\,dv=O(R^{1+\rho}).
\end{equation}
We give the details at zero. At one use the complementary quantile
with reversed ranks. In either case
$p_i^*(v)\le C v^{1/(b+s)}$ for $0<v<1/2$ by the beta tails,
since the pooled correction lies between $x$ and $y$ and all
individual upper tails have order $t^b$ in the affected ordinary
coordinates. Also $p_i(v)\le C v^{1/(2(b+s))}$.
For this last estimate, rescale the individual lift so its
unconditional norm $N$ on the radial plane has both axial values
one. Such a rescaling preserves the slope at a given logarithmic
rank. Then
\[
 \max(1,r)\le N(r,1)\le 1+r .
\]
A supporting linear form $Ar+B$ has $0\le A,B\le1$, so the
logarithmic slope is at most $r$ and its complement at most
$1/r$. The probability of radius below $r\le1$ is comparable
to $r^n$, and the probability above $r\ge1$ to $r^{n-d_i}$.
The contact identity $q_i=1-L_i'(T_i)$ gives the claim, since
$n,d_i-n\le2(b+s)$.

Set $E=R^{b+1+\gamma}$ and $w=R^{b+\gamma/2}$. The inequality
$(\sqrt p-\sqrt z)^2\le D(p\Vert z)$ follows by Jensen's inequality
applied to the square root likelihood ratio, followed by
$-\log t\ge1-t$. Thus
$|p-z|\le D(p\Vert z)+2\sqrt{zD(p\Vert z)}$.
Cauchy--Schwarz gives
\[
 \int_w^{1/2}\frac{|p_i-p_i^*|}{v}\,dv
 \le C\left(\frac Ew+
  \sqrt{E|\log w|\,w^{1/(b+s)-1}}\right)=O(R^{1+\rho}).
\]
Here $b\ge1$ and $\gamma$ is fixed, so both powers of $R$ are
strictly larger than one for small $s$. Averaging over $(w,2w)$
and using monotonicity gives $p_i(w)\le C R^{1+\rho}$ after
possibly decreasing $\rho$. This controls the integral from
$R^{4(b+1)}$ to $w$ at the cost of a logarithmic factor.
The power bounds handle the rest. This proves \eqref{eq:qweighted}.

We next pass to logarithmic radii. Put
$t_1(v)=T_1(1-v)$, $t_j(v)=T_j(v)$ for $j>1$, and use $t_i^0$
for the corresponding Cauchy log radii, obtained from
$\frac12\log((1-q_i^0)/q_i^0)$ in the same rank convention.
With $e_1=b+s$, $e_j=b$ we have
\[
 |t_i'|=\frac{1}{d_i J_i(v)},\qquad
 J_i(v)=\frac{2e_i}{d_i}v-\int_0^v p_i(w)\,dw .
\]
This is the integrated quantile from Theorem~\ref{thm:main},
with ranks reversed in slot one. The same formula holds for the
Cauchy profiles. Both $J_i,J_i^0$ are comparable to $v(1-v)$
by concavity, their bounded derivatives and convergence of their
midpoint values to positive numbers.

The functions $p_i^*-p_i^0$ vanish for $v>CV$, are $O(R)$ and
have integral against $dv/v$ of absolute value $O(R)$, by the
power estimates at zero. Write $c_i=t_i(1/2)-t_i^0(1/2)$.
Then
\[
 |t_i(v)-t_i^0(v)-c_i|
 \le C R^{1+\rho}+ C R\min(1,V/v).
\]
Indeed on $v<1/2$ integrate the derivative difference, bounded
at $w$ by $Cw^{-2}\int_0^w|p_i-p_i^0|$.
For $p_i-p_i^*$ use Fubini and \eqref{eq:qweighted}.
For $p_i^*-p_i^0$ use both its weighted integral and its
$L^1$ bound $O(RV)$. On $v>1/2$ integrate instead from the right
endpoint in the primitive, using equality of means.

The median normalization gives $|c_i|\le CR^{1+\rho}$ after
decreasing $\rho$. Indeed on $[1/8,7/8]$ the quantiles $p_i$
stay uniformly away from zero and one by monotonicity and
convergence in measure to the corresponding critical beta quantiles.
Here $p_i^*=p_i^0$, so \eqref{eq:individualcost} bounds
$|\ell(p_i)-\ell(p_i^0)|$ by $C\sqrt E$ except on a set of
measure less than $1/8$. The common random shift
$T_i-\tfrac12\log((1-q_i)/q_i)$ therefore differs from $c_i$
by $O(R^{1+\rho}+\sqrt E)$ on a set of ranks of measure greater
than half. Its lower median is zero and $\sqrt E=O(R^{1+\rho})$
for some $\rho>0$.

We may now integrate the slopes. The derivative of $H_i(e^t)$
is $(1+e^{2t})^{-1}-q_i(T_i^{-1}(t))$ almost everywhere.
In the first term at $t=t_i(v)$ we may replace $t_i$ by $t_i^0$
at total integrated cost $O(R^{1+\rho})$ in $dt$. In fact its
derivative is bounded between these arguments in absolute value
by $C p_i^0(v)(1-p_i^0(v))\le C[v(1-v)]^\omega$ for a fixed
$\omega>0$. Integrate the preceding bound on $|t_i-t_i^0|$
against $C[v(1-v)]^{\omega-1}dv$, decreasing $\rho$ if needed.
Replacing $p_i$ by $p_i^*$ costs $O(R^{1+\rho})$ by
\eqref{eq:qweighted}. On $v\le CV$, the bound for $p_i(v)$ gives
$|t_i'|=(1+O(R^\rho))/(2e_i v)$, with a possibly smaller $\rho$.
Hence the signed change in $H_i$ from radius zero to $e^{t_i(v)}$
is, up to $O(R^{1+\rho})$ uniformly,
\[
 \int_v^1 \frac{p_1^0-p_1^*}{2e_1 w}\,dw\quad(i=1),\qquad
 \int_0^v \frac{p_j^*-p_j^0}{2b w}\,dw\quad(j>1),
\]
where the quantiles in each integral are evaluated at $w$.

Write $V_1=V$ and $V_j=D_jR^b$ for $j>1$.
In these integrals put $w=V_i u$. By \eqref{eq:tailseries},
on each fixed bounded $u$-interval the original quantile is
$R u^{1/e_i}(1+O(R))$. The two distances at the same pooled
rank are $R u^{1/(b+s)}$ and $R u^{1/b}$ up to relative
$O(R)$ errors, since $G(G_j^{-1}(V_j u))=V u(1+O(R))$.
The logistic mean differs from their geometric mean by a relative
$O(R)$. Thus over $0<u<1$ the comparison quantile is
$R u^{1/a}(1+O(R))$, and for $u\ge1$ it agrees with the original
up to relative $O(R)$ on the affected bounded interval. These
claims also cover a change of the clipping decision, since in that
case the two distances differ by a relative $O(R)$. The integrated
error is $O(R^2)$ by the positive powers of $u$.

Integrating the powers gives the two formulas in the theorem with
$y_i=\min(1,(v/V_i)^{1/e_i})$. At radius $r=e^{t_i(v)}$ we can
use instead the displayed $y_i$ of the statement, with error
$O(R)$ in the arguments. Indeed $|t_i-t_i^0|=O(R)$ and
$p_i^0(v)/(1-p_i^0(v))$ equals $e^{-2t_1^0(v)}$ for $i=1$,
or $e^{2t_j^0(v)}$ otherwise. Apply the tail expansion up to
$v=V_i$ and monotonicity beyond it. The powers in the formulas
are uniformly H\"older continuous of exponent $1/2$, so a decrease
of $\rho$ absorbs this error. Taking the limit at infinity proves
the asymptotic at infinity.

To see exact equality of the limits, set $R_i'=\lim_{r\to\infty}rU_i(r)$,
the horizontal radius of the lifted body. Fix its vertical endpoint
$U_i(0)e_{n+1}$. It belongs to a contact tuple by the full support
of the contact marginals. With this column fixed the largest
determinant is $U_i(0)\prod_{j\ne i}R_j'$, using orthogonal horizontal
columns at the equators of the other bodies. Thus $U_i(0)/R_i'$
is independent of $i$, proving the equality.
\end{proof}

\section{Certified finite concave programs}\label{se:finite}

The simplex formula also gives a precise test for special profiles. For computing the general value it is useful to have two-sided bounds requiring no trial continuous distribution. Let
\[
 L=\prod_i\left(\pi^{n/2}\frac{\Gamma((d_i-n)/2)}
 {\Gamma(d_i/2)}\right)^{a_i},\quad
 R_*=\max_i(B/L)^{1/\beta_i},
\]
\[
 \delta_i(R)=2^{d_i}\left[e^{-nR}+
 \frac{n}{d_i-n}R_*^{d_i-n}e^{-(d_i-n)R}\right],
\]
where $B$ is from \eqref{eq:compact}. For an integer $N\ge1$ and $R>0$, choose endpoints
\[
 -R=x_{i,0}<x_{i,1}<\cdots<x_{i,N}=R.
\]
Write $l_{ik}$ and $z_{ik}$ for the length and midpoint of each interval. Let $\mathcal W_N$ be the arrays $w\ge0$ on $\{1,\ldots,N\}^m$ whose one-coordinate marginals are all uniform. Put
\begin{align*}
 F_N(R)=\max_x\bigg\{&
 \sum_{i,k}\frac{a_i}{N}\big(\log(Nl_{ik})+nz_{ik}\big)\\
 &-\max_{w\in\mathcal W_N}\sum_{\mathbf k}w_{\mathbf k}\,
 M(z_{1k_1},\ldots,z_{mk_m})\bigg\}.
\end{align*}
This objective is strictly concave in the free endpoints. The logarithms enforce strictly positive lengths at the maximum. Each occurrence of $M$ requires a unique scalar root in \eqref{eq:q}. The finite inner maximization is a linear program.

\begin{proposition}\label{prop:finite}
If $\delta_i(R)<1$ for all $i$, then
\[
 -\frac{mR}{N}\ \le\
 \log\frac{C(d)}{\omega}-F_N(R)\
 \le\ \frac{2mR}{N}+\sum_i a_i\log\frac1{1-\delta_i(R)} .
\]
In particular $R$ of order $\log N$ with a sufficiently large coefficient gives error $O_d((\log N)/N)$.
\end{proposition}
\begin{proof}
For fixed endpoints, finite linear programming duality gives numbers $v_{ik}$ with $\sum_i v_{ik_i}\ge M((z_{ik_i})_i)$ and total $\sum_{i,k}v_{ik}/N$ equal to the inner maximum. On interval $k$ take $L_i=v_{ik}+l_{ik}/2$, and put $u_i=0$ outside the log-radius window. The coordinate derivatives of $M$ are at most one, so $\sum_i L_i(t_i)\ge M(t)$. Applying Jensen's inequality to $\log\int e^{nt-d_iL_i(t)}\,dt$ with the density $1/(Nl_{ik})$ on interval $k$ gives the objective minus at most $\sum_{i,k}l_{ik}/(2N)=mR/N$ for the log product of the norms after subtracting $\log\omega$. This proves the lower bound.

For the upper bound take a radial extremizer normalized as in \eqref{eq:radbounds}. The quotient is at least $L$ by the unit balls, so $1\le R_i\le R_*$. The integral $Z_i$ is at least $2^{-d_i}R_i^n/n$ from $0<r<R_i$. The two tails in \eqref{eq:radbounds} imply that the mass of $P_i$ outside $[-R,R]$ is at most $\delta_i(R)$. Truncation therefore loses at most $\sum_i a_i\log(1/(1-\delta_i(R)))$ in the log norm product. Rescale one input by a constant to normalize the original determinant supremum to one. This does not change the tail probabilities.

Partition each truncated normalized density into $N$ equal masses, giving the endpoints above. Its entropy is at most $\sum_k\log(Nl_{ik})/N$ by Jensen's inequality within each interval. Replacing its mean by the midpoint mean costs at most $R/N$. Couple the interval indices by an inner maximizing array, then sample from the conditional densities within each interval. The expected $M$ differs from the midpoint value by at most $mR/N$ in total. Applying the identity in \eqref{eq:major} to the truncated log norm product and the inequality $\sum L_i\ge M$ proves the claim, since $\sum_i na_i=n\le m$.
\end{proof}

\section{Compactness modulo affine transformations}\label{sec:compact}

The classification also describes all near-extremizers in the limit. We give a compactness argument that keeps the horizontal geometry of the lifts.

\begin{proposition}\label{prop:precompact}
Let $u_{i,k}\ge0$ have $\norm{u_{i,k}}_{d_i}=1$ and let their determinant suprema tend to $1/C(d)$. After common affine changes of variables with the individual norm-preserving multipliers, a subsequence converges strongly in every $L^{d_i}$ to the tuple $(\omega^{-a_i}U_i(|\cdot|))_i$ of Theorem~\ref{thm:main}.
\end{proposition}
\begin{proof}
We first record a volume estimate. Given $j$ centered ellipsoids in $\R^l$, $1\le j\le l$, of volume radii $r_1,\ldots,r_j$, one can select a vector from each so that their exterior product has norm at least $\prod_i r_i$. Normalize the radii to one. Take a longest vector among all the ellipsoids, of length $M\ge1$, and project the others onto its orthogonal complement. Each projected ellipsoid has volume radius at least $M^{-1/(l-1)}$: the product of its semiaxes times the central half-chord in the projecting direction equals the product of the original semiaxes, by a shear along the projecting direction. Induction gives the bound $M^{1-(j-1)/(l-1)}\ge1$ after lifting the chosen vectors back. The case $j=1$ starts the induction.

For each tuple take the convex lifts $B_i$ from Lemma~\ref{lem:lift}, suppressing the sequence index. Then $V_i(B_i)\ge1$, and their product with exponents $a_i$ tends to one by sharpness. Hence all $V_i(B_i)$ tend to one. In each $B_i$ choose a centered ellipsoid $E_i$ with $E_i\subseteq B_i\subseteq m E_i$. Indeed in coordinates given by a maximal absolute determinant basis from that body, the body contains the unit cross-polytope and lies in the unit cube. Use the inscribed ball of radius $1/\sqrt m$ in these coordinates.

Write $E_i$ as the image of the Euclidean unit ball under
\[
 (y,s)\longmapsto (S_i y+h_i s z_i,h_i s)
\]
where $h_i>0$ and $S_i$ is positive definite. This form follows by first taking the last axis in the domain along the last row of a defining matrix, then using polar decomposition. Set $s_i=(\det S_i)^{1/n}$, $R_i=s_i/h_i$. Direct change of variables gives $V_i(E_i)^{a_i}$ equal to a fixed positive constant times $h_i R_i^{na_i}$. The determinant of one pole in slot $i$ and equatorial vectors in the other slots can attain at least $h_i\prod_{j\ne i}s_j$ by the volume estimate. Consequently
\[
 \frac{\prod_i V_i(B_i)^{a_i}}{\DD(B_1,\ldots,B_m)}
 \le C_1\frac{\min_i R_i}{\prod_i R_i^{\beta_i}}
\]
for a fixed $C_1$. Normalize $\min_iR_i=1$ by a common horizontal dilation, rescaling each body to preserve its $V_i$. Thus $R_i$, $h_i$ and $s_i$ remain bounded above and away from zero. Apply a common horizontal map of determinant one to make $S_1=s_1 I$ and a common shear to make $z_1=0$. Reapply polar decomposition to the other horizontal matrices.

We claim all semiaxes of all $S_i$ stay bounded. This is immediate for $n=1$. Otherwise let $M$ be the largest semiaxis among $i\ne1$. Choose its vector, reserve slot one for an arbitrary equatorial vector, and reserve a different remaining slot for its pole. The $n-2$ other equatorial ellipsoids project perpendicular to the chosen vector to volume radii at least $cM^{-1/(n-1)}$ by the same projection formula, with $c>0$ fixed. Choose their vectors by the volume estimate, then choose the vector of slot one perpendicular to all the chosen vectors. The determinant including the pole is at least $c' M^{1/(n-1)}$. The uniform determinant bound proves the claim. The lower bounds on the $s_i$ now also bound all semiaxes away from zero. Finally two poles in slots $1,i$ and suitable equatorial vectors elsewhere give a determinant at least a fixed multiple of $|z_i|$.

The bodies lie between fixed concentric balls. A subsequence converges in the Hausdorff metric and the limits attain \eqref{eq:body}. Their gauge profiles converge in $L^{d_i}$ by domination by a fixed multiple of $(1+|x|)^{-1}$. The original transformed inputs are bounded above by these respective profiles before passage to the limit, and the differences of the $d_i$th powers have integrals tending to zero. As $d_i>1$ this implies strong convergence of the inputs themselves. A final fixed affine normalization and Theorem~\ref{thm:main} finish the proof.
\end{proof}

\section{Distance products and critical subsets}\label{sec:product}
The second multilinear question in \cite[(1.6)]{chen} concerns the product of three distances. We treat any number of nonnegative functions. Let $V=\{1,\dots,N\}$, $N\ge2$, take $0<p_i<\infty$ and let $r_{ij}=r_{ji}\ge0$ for distinct indices. A factor with zero exponent is omitted. Write
\[
 \sigma_i=n/p_i,\qquad d_i^*=\sum_{j\ne i}r_{ij},\qquad
 R(S)=\sum_{\{i,j\}\subset S} r_{ij},\qquad
 b(S)=\sum_{i\in S}\sigma_i-R(S).
\]
Here and below $\{i,j\}$ denotes an unordered pair of distinct indices. Our sharp constant $C_\times$ refers to
\begin{equation}\label{eq:prod}
 \prod_i\norm{f_i}_{p_i}\le C_\times A(f),\qquad
 A(f)=\esssup_{x_1,\ldots,x_N}
 \prod_i f_i(x_i)\prod_{i<j}|x_i-x_j|^{r_{ij}} .
\end{equation}
We call a set tight if $b(S)=0$. The \emph{strict range} is $b(V)=0$ and $b(S)>0$ for every nonempty proper $S$.

\begin{theorem}\label{thm:subset}
The constant in \eqref{eq:prod} is finite if and only if
\begin{enumerate}[label=(\roman*)]
 \item $b(V)=0$ and $b(S)\ge0$ for every $S\subseteq V$,
 \item no two tight sets $S\subsetneq T$ satisfy $|T\setminus S|=1$.
\end{enumerate}
In the strict range sharp extremizers exist. Every extremizing sequence with unit norms has a strongly converging subsequence after common translations and dilations with the norm-preserving amplitudes. Theorem~\ref{thm:vertex} below gives an explicit limit formula with certified error and recovers all the extremizing tuples from finite sets.
\end{theorem}

For $N=3$ this is exactly the entire finite range in Chen \cite[Theorem~3.5]{chen}: positivity of each $\sigma_i$ handles the singletons and $\sigma_i<d_i^*$ handles their complements. For $N>3$ Chen asked immediately after Theorem~3.7 whether these same individual conditions and homogeneity suffice. Already for $N=4$, setting all $r_{ij}=1$ and
\[
 (\sigma_1,\sigma_2,\sigma_3,\sigma_4)=(1/4,1/4,11/4,11/4)
\]
gives $b(\{1,2\})<0$ while every individual condition holds. The choice $(1/2,1/2,5/2,5/2)$ lies on a finite boundary face. The difference between the two tests in the theorem first occurs internally for $N=5$, for example with unit powers and $(1/2,1/2,2,7/2,7/2)$. The first two and the first three indices are tight and differ by a singleton.

The sufficiency of the two conditions for boundedness can also be deduced from the integral characterization of Zhou \cite[Theorem~1.1]{zhou} or Zhou, Yang and Wang \cite[Theorem~1.1]{zyw}. Indeed take small $\varepsilon>0$, integral exponents $1/P_i=1-\varepsilon/p_i$ and inverse-distance powers $\varepsilon r_{ij}$. The subset deficits are $\varepsilon b(S)$, the strict collision tests are automatic for small $\varepsilon$, and the critical differences must satisfy $\sum_{i\in T\setminus S}1/P_i\ge1$, exactly condition (ii) for sufficiently small $\varepsilon$. Bounding one factor by $A(f)^\varepsilon$ in $\int\prod_i f_i(x_i)^{p_i}\,dx$ leaves the integral theorem with inputs $f_i^{p_i-\varepsilon}$. We give a direct proof because a uniform estimate on the scales of the level sets is needed for the sharp problem.

\subsection{Necessity and the simultaneous choice of scales}
Homogeneity gives $b(V)=0$. Taking indicators of balls of radius $\eta$ centered at zero for $i\in S$ and unit balls in all other slots gives $\eta^{b(S)}\le C$ as $\eta\downarrow0$. If $S$ and $S\cup\{i\}$ are tight then $\sigma_i=\sum_{j\in S}r_{ij}$. In the same test replace the $i$th function by
\[
 |x|^{-\sigma_i}{\bf1}_{\{\eta\le |x|\le1\}} .
\]
Its norm is $(\omega\log(1/\eta))^{1/p_i}$, while the edges from $i$ to $S$ cancel the entire power of $|x|$ in the supremum. The other internal edges of $S$ contribute at most a constant times $\eta^{R(S)}$. This proves necessity of (ii).

Now assume (i) and (ii). Let $v_n$ be the volume of the unit ball, $D_0=R(V)$, $P=\sum_i1/p_i$ and
\[
 \delta=\min\{b(S):b(S)>0\}>0,\quad
 c=(2N)^{-1/n},\quad
 C_0=v_n^P c^{-D_0}.
\]
For functions of norm one take the decreasing rearrangement $f_i^*$ on $(0,\infty)$ with respect to volume. Its dyadic samples satisfy
\begin{equation}\label{eq:sample}
 U_i(k)=(v_n2^{nk})^{1/p_i} f_i^*(v_n2^{nk})\le1,\qquad
 1\le(2^n-1)\sum_{k\in\Z} U_i(k)^{p_i}.
\end{equation}
The second assertion is upper integration on each dyadic volume interval.

For every choice of integers $k_i$ we have
\begin{equation}\label{eq:envelope}
 \prod_i U_i(k_i)\le C_0 A(f) 2^{-\Phi(k)},\qquad
 \Phi(k)=\sum_{i<j}r_{ij}\max(k_i,k_j)-\sum_i\sigma_i k_i.
\end{equation}
If a sample vanishes the estimate is immediate. Otherwise choose thresholds just below the rearranged values and select points in order of increasing $k_i$. When selecting slot $i$, exclude balls of radius $c2^{k_i}$ around all previous points. Their total volume is less than half the available volume, so a point can be chosen at which the original function exceeds its threshold. We may use approximate continuity points, where the product bound holds simultaneously by continuity of the kernel. Let the thresholds increase to the indicated values.

If $k_{i_1}\le\cdots\le k_{i_N}$, telescoping the gaps gives
\begin{equation}\label{eq:gaps}
 \Phi(k)=\sum_{l=1}^{N-1} b(\{i_1,\ldots,i_l\})(k_{i_{l+1}}-k_{i_l}).
\end{equation}
For every $i$ there exists $j\ne i$ belonging to exactly the same tight sets as $i$. Indeed the tight sets are closed under union and intersection, since $b$ is submodular and nonnegative. Intersect all tight sets containing $i$ to form $T$, and take the union $S$ of all tight subsets of $T$ omitting $i$, including the empty set. An index belongs to $T\setminus S$ exactly when its membership agrees with $i$ in every tight set, by intersecting any given tight set with $T$. Now use (ii). For such a pair every gap separating it in \eqref{eq:gaps} has positive coefficient, whence $\Phi(k)\ge\delta|k_i-k_j|$. In the strict range this holds for every pair.

\begin{lemma}\label{lem:heights}
There is an explicitly computable $h>0$ depending only on the parameters such that every tuple with unit norms and
\[
 A(f)\le M_0=2^{D_0+1}v_n^{-P}
\]
admits integers $k_i^*$ with $\prod_i U_i(k_i^*)\ge h$ and
\[
 \Phi(k^*)\le \log_2(C_0 M_0/h).
\]
In particular $A(f)\ge h/C_0$.
\end{lemma}
\begin{proof}
The samples tend to zero at either end by integrability and monotonicity of the rearrangement. Take maximizing indices $k_i^*$ and let $H_i=U_i(k_i^*)$, $H=\prod_iH_i$. Fix the other indices at their maxima in \eqref{eq:envelope}. For each $i$ choose the partner $j$ above. With $D=C_0M_0>1$,
\[
 U_i(k)/H_i\le \min\big(1,(D/H)2^{-\delta|k-k_j^*|}\big).
\]
Summing this envelope in \eqref{eq:sample} gives
\[
 1\le H\prod_i
 \left[(2^n-1)
 \left(3+\frac{2}{\delta}\log_2(D/H)+
 \frac{2}{1-2^{-\delta p_i}}\right)\right]^{1/p_i}.
\]
The right side tends to zero as $H\downarrow0$. For a concrete choice take $h=2^{-m_0}$ with $m_0$ an integer larger than $P/\log 2$ for which the right side at $H=h$ is less than one. Such a choice works for all $H\le h$ by differentiating the logarithm of the displayed expression with respect to $-\log_2 H$. The remaining conclusions follow from \eqref{eq:envelope}.
\end{proof}

The normalized unit-ball indicators have $A(f)\le M_0/2$, so this lemma proves boundedness in the entire claimed range. We next use its uniform estimates for the extremal problem.

\subsection{A bounded normalization on the sphere}
Assume the strict range. Put
\[
 L_0=\left\lceil\delta^{-1}\log_2(C_0M_0/h)\right\rceil,\quad
 v=v_n2^{-nL_0},\qquad
 c_0=\tfrac12h\min_i(v_n2^{nL_0})^{-1/p_i}.
\]
For unit norms and $A(f)\le M_0$, change each $f_i$ to $s^{\sigma_i}f_i(s\,\cdot)$ with $s=2^{k_1^*}$. By \eqref{eq:gaps} the new maximizing indices have absolute values at most $L_0$. Consequently each set $E_i=\{f_i>c_0\}$ has volume at least $v$. We again work with precise representatives on points of approximate continuity.

The graph of the positive $r_{ij}$ is connected: a separation without edges would contradict strict positivity for both parts. Let
\[
 \eta=\min\big(1,(v/(2Nv_n))^{1/n}\big),\qquad
 D_1=\max_{r_{ij}>0}
 \left(\frac{M_0}{c_0^N\eta^{D_0-r_{ij}}}\right)^{1/r_{ij}}.
\]
For each edge $ij$, any chosen points of $E_i,E_j$ are at distance at most $D_1$. Indeed fill the other slots successively from their sets avoiding balls of radius $\eta$ about all previously chosen points. Every remaining edge contributes at least its power of $\eta$. After translating a point of $E_1$ to zero, connectedness puts every $E_i$ inside the ball of radius $D_2=(N+1)D_1$, using an incident edge twice if needed for $E_1$.

Now fix any point $x$ in slot $i$ and fill all other slots by the same avoidance rule. The distances from $x$ to these points are at least
\[
 \max(\eta,|x|-D_2)\ge \frac{\eta}{1+D_2+\eta}(1+|x|).
\]
It follows that
\begin{equation}\label{eq:cap}
 f_i(x)(1+|x|^2)^{d_i^*/2}
 \le B_i^*=\frac{M_0}{c_0^{N-1}\eta^{D_0-d_i^*}}
 \left(\frac{1+D_2+\eta}{\eta}\right)^{d_i^*}.
\end{equation}

Let $\xi(x)=(2x,|x|^2-1)/(1+|x|^2)$ be inverse stereographic projection. Use the spherical functions and measures
\begin{equation}\label{eq:sphere}
 F_i(\xi(x))=(1+|x|^2)^{d_i^*/2}f_i(x),\qquad
 d\nu_i(\xi(x))=(1+|x|^2)^{-p_i d_i^*/2}\,dx.
\end{equation}
Each $\nu_i$ is finite, nonatomic and has full support, since $d_i^*>\sigma_i$ by applying the strict test to $V\setminus\{i\}$. The norms are unchanged, and the supremum becomes
\[
 \esssup_{\xi_i\in\st^n} W(\xi_1,\ldots,\xi_N)\prod_i F_i(\xi_i),
 \qquad W(\xi)=\prod_{i<j}(|\xi_i-\xi_j|/2)^{r_{ij}}.
\]
This follows directly from the chord formula. Let
\begin{equation}\label{eq:Bstar}
 B_*=\max\left(1,(C_0/h)^{1/N}\max_i B_i^*\right).
\end{equation}
For all tuples in the lemma we may first perform the translations and dilations, and then divide each component by $A(f)^{1/N}$. The resulting spherical supremum is one and the functions are bounded by $B_*$. This normalization applies to every extremizer and to the tail of every extremizing sequence.

\subsection{Compactness, regularity and contact equations}
For bounded nonnegative functions on the sphere with supremum at most one, replace one slot by
\begin{equation}\label{eq:replace}
 \widehat F_i(\xi_i)=
 \left[\esssup_{(\xi_j)_{j\ne i}}
 W(\xi)\prod_{j\ne i}F_j(\xi_j)\right]^{-1}.
\end{equation}
This increases the component almost everywhere and preserves the bound, by Fubini. We record why uniform control holds for an entire sequence. Suppose the current components are bounded above by $B'$ and their norms are bounded below by $l>0$. The sets where
$F_j>(l^{p_j}/(2\nu_j(\st^n)))^{1/p_j}$ have measure at least $l^{p_j}/(2(B')^{p_j})$ in their respective measures. By compactness and absence of atoms, the largest measure of a ball of radius $\tau$ tends to zero with $\tau$. We may thus choose the other points a uniform distance apart and from any prescribed $\xi_i$, on a positive-measure set of tuples. This bounds the denominator in \eqref{eq:replace} below uniformly. It is also bounded above by $(B')^{N-1}$ and is uniformly Hölder continuous in $\xi_i$ by the same property of $W$. Consequently the replacement is positive and has uniform bounds and modulus of continuity. Repeating once for each slot retains uniform estimates, with possibly different constants at each of the finitely many steps.

Take a normalized extremizing sequence as above. The products of the norms before and after all replacements tend to the same sharp value. Each individual norm ratio is at least one, so each tends to one. The nonnegative differences of the corresponding $p_i$th powers tend to zero in $L^1(\nu_i)$. A subsequence of the replacements converges uniformly, by Arzelà--Ascoli, to a positive extremizing tuple. The original components converge strongly in $L^{p_i}$ along it, since their powers converge in $L^1$ and they are uniformly bounded on finite measure spaces. Undoing the common amplitude normalization gives the claimed compactness for unit norms. This proves the remaining assertions on existence in Theorem~\ref{thm:subset}.

For any extremizer \eqref{eq:replace} is an equality almost everywhere in every slot. This yields positive continuous representatives with a positive minimum on the sphere. By full support, equality then holds everywhere for these representatives. In fact their logarithms are Lipschitz and locally semiconcave in smooth charts. At any maximizing tuple for the denominator all positive-weight distances are bounded below, since the maximum is bounded below and the inputs are bounded. On a uniform neighborhood of the chosen point the functions $-\log W$ with those other arguments have bounded first and second derivatives. Their translates touch $\log F_i$ from above by \eqref{eq:replace}. The resulting two-point and second-difference inequalities give the assertions.

Finally there is a coupling of $F_i^{p_i}\nu_i/\int F_i^{p_i}\,d\nu_i$ supported on the tuples attaining the supremum. Perturbing each $F_i$ by a continuous exponential and applying the separation argument of Lemma~\ref{lem:coupling} proves this statement. In Euclidean variables the corresponding coupled points satisfy almost surely
\[
 \nabla\log f_i(x_i)=-\sum_{j:r_{ij}>0}
 r_{ij}\frac{x_i-x_j}{|x_i-x_j|^2}.
\]
Indeed the functions are differentiable at almost every sampled point and the supremum is attained there.

\subsection{Sharp constants and extremizers from finite vertex sets}
For $0<\varepsilon<1$, take a finite Borel partition $(E_k)$ of $\st^n$ of Euclidean diameter at most $\varepsilon$ per cell and of positive measure for every $\nu_i$, discarding null cells. Choose representatives $\zeta_k\in E_k$ and put $w_{\mathbf k}=W((\zeta_{k_i})_i)$ for ordered $N$-tuples of cells. Such partitions can be obtained by subdividing spherical angular coordinates, ignoring the null polar boundaries. The cell masses are integrals of the explicit measures \eqref{eq:sphere}. Define a polytope by
\begin{equation}\label{eq:polytope}
 (1-N)\log B_*\le z_{ik}\le\log B_*,
 \qquad \sum_i z_{i k_i}\le-\log w_{\mathbf k}\quad(w_{\mathbf k}>0).
\end{equation}
Let $\mathcal V_\varepsilon$ be its finite vertex set and put
\[
 \Psi(z)=\sum_i\frac1{p_i}\log\sum_k \nu_i(E_k)e^{p_i z_{ik}},
 \qquad C_\varepsilon=\max_{z\in\mathcal V_\varepsilon}\exp\Psi(z).
\]
In particular this is a finite formula using just the parameters and the selected partitions.

\begin{theorem}\label{thm:vertex}
Throughout the strict range,
\[
 \frac{C_\varepsilon}{1+\Delta_\varepsilon}
 \le C_\times\le(1+\Delta_\varepsilon)C_\varepsilon,\qquad
 \Delta_\varepsilon=B_*^N\!\sum_{i<j:r_{ij}>0}
       \max(1,r_{ij})\,\varepsilon^{\min(1,r_{ij})}.
\]
Regard $e^{z_{ik}}$ as a step function on $E_k$ in slot $i$, and normalize each component to norm one. Up to translations and dilations of the original variables, the unit-norm extremizers are exactly the strong subsequential limits as $\varepsilon\downarrow0$ of normalized vertices satisfying
\[
 \log C_\varepsilon-\Psi(z)\le 2\log(1+\Delta_\varepsilon).
\]
The limit statement uses the inverse of \eqref{eq:sphere}. Separate multipliers give arbitrary nonzero extremizers.
\end{theorem}
\begin{proof}
On a product of cells, the difference between $W$ and its sampled value is at most $\Delta_\varepsilon/B_*^N$. Indeed all factors are at most one, and each chord divided by two changes by at most $\varepsilon$. Each feasible vertex therefore yields a step tuple with supremum at most $1+\Delta_\varepsilon$. This proves the lower bound.

Conversely, take a normalized extremizer with supremum one and cap $B_*$. On each cell replace each function by its local $p_i$-mean. The product of the means on any tuple of cells times $w_{\mathbf k}$ is at most $1+\Delta_\varepsilon$, by bounding the means by the cell essential suprema. Divide every component by $(1+\Delta_\varepsilon)^{1/N}$. Raising values below $B_*^{1-N}$ to this floor preserves the grid inequalities because $w_{\mathbf k}\le1$ and all other factors are at most $B_*$. The logarithms now give a point $z$ in \eqref{eq:polytope} with
\[
 \Psi(z)\ge\log C_\times-\log(1+\Delta_\varepsilon).
\]
The log-sum-exp objective is convex, hence its maximum on this polytope is achieved at a vertex. This proves the upper bound. The total norm gain due to the floor is a factor at most $(1+\Delta_\varepsilon)^2$. Since the change is monotone, componentwise normalized densities converge in $L^1$ to the given extremal densities. Here the cell means before flooring converge uniformly by continuity.

It remains to show that vertices alone recover every profile. Write the preceding point as a convex combination $z=\sum_v\lambda_v v$ of vertices. Let $P_i^z(k)$ denote the normalized masses proportional to $\nu_i(E_k)e^{p_i z_{ik}}$. Expanding the logarithms gives the exact identity
\[
 \sum_v\lambda_v\Psi(v)-\Psi(z)
   =\sum_v\lambda_v\sum_i p_i^{-1}
     D_{\rm KL}(P_i^z\Vert P_i^v),
 \qquad D_{\rm KL}(P\Vert Q)=\sum_kP(k)\log\frac{P(k)}{Q(k)} .
\]
Thus the weighted mean of
$\log C_\varepsilon-\Psi(v)+\sum_i p_i^{-1}D_{\rm KL}(P_i^z\Vert P_i^v)$
is at most $2\log(1+\Delta_\varepsilon)$. Some vertex satisfies this same bound. Its normalized cell masses converge in total variation to those of $z$, by the elementary inequality $\norm{P-Q}_1^2\le2D_{\rm KL}(P\Vert Q)$. This is also $L^1$ convergence for the corresponding normalized densities, since both are constant on each cell. Taking roots gives strong convergence in each $L^{p_i}$. Conversely the vertices in the stated window are extremizing by the two bounds and the estimate of their actual supremum. Any strong limit is extremal by almost everywhere subsequential convergence. The compactness argument in the preceding subsection applies directly to these step functions, whose upper and lower bounds are uniform after normalization. This completes the recovery result.
\end{proof}

\subsection{Sharp factorization at a tight set with two remaining indices}

For a tight set $S$ write $C(S)$ for the sharp constant using its
internal edges and exponents. In particular $C(V)=C_\times$.

\begin{theorem}\label{thm:boundarypair}
Assume the finiteness conditions of Theorem~\ref{thm:subset}.
Suppose $S$ is nonempty and tight, with $V\setminus S=\{u,v\}$.
For $j=u,v$ put
\[
 R_j=\sum_{i\in S}r_{ij},\qquad s_j=\sigma_j-R_j,\qquad
 h_j=1/p_j,\qquad h=h_u+h_v.
\]
Then $s_u,s_v>0$, $s_u+s_v=r_{uv}$, and
\[
 C(V)=C(S)\,\omega^h
 \operatorname{B}(s_u/h,s_v/h)^h
 \prod_{j=u,v}(h_j/h)^{h_j}.
\]
If either $R_j$ is positive, no nonzero extremizer exists.
If both vanish the problem splits into independent factors.
In particular this gives every finite boundary constant for $N=4$.
\end{theorem}

\begin{proof}
The two assertions about the $s_j$ follow from the tests for
$S\cup\{j\}$ and $V$. Write $r=r_{uv}$. First we compute the best
constant $K$ in
\[
 \prod_{j=u,v}\left(\int_{\R^n}
 g_j(y)^{p_j}|y|^{-p_jR_j}\,dy\right)^{1/p_j}
 \le K\esssup_{y,z}g_u(y)g_v(z)|y-z|^r .
\]
As in Tolmachev \cite[Section~2]{tol}, we may symmetrically rearrange both functions about zero. The weighted norm assertion
follows by integrating over level sets. For the supremum, if two
positive superlevel sets have volume radii $a,b$, their essential
maximum distance is at least $a+b$ by Brunn--Minkowski applied to
their density points and the reflection of the second set. Hence
the rearrangement can only reduce the supremum. For finite positive
supremum each function has bounded positive superlevel sets and is
bounded above up to null sets, as follows by fixing two distinct
points of positive value in the other slot using Fubini.

Normalize the right-hand supremum to one. Truncate each rearrangement
to a ball strictly inside its positive support. Thus its nonzero values
are bounded above and below. Write $G_j(t)=\log g_j(e^t)$ on the
resulting log-radius interval and take increasing quantiles $T_j$
for the densities proportional to
$\exp(p_j(s_jt+G_j(t)))$. Put
$X=T_u(q)$, $Y=T_v(1-q)$, $D=X-Y$, $0<q<1$.
These quantiles are locally absolutely continuous, with derivatives
comparable to the reciprocal of the rank, by the bounds on $g_j$.
Here $D$ increases from $-\infty$ to $+\infty$.
The radial supremum condition gives
$G_u(X)+G_v(Y)\le-r\log(e^X+e^Y)$ almost everywhere.
Taking logarithms of the two density change-of-variables identities,
the logarithm of the norm product minus $h\log\omega$ is at most
\[
 \int_0^1
 \big[h_u\log X'+h_v\log(-Y')+
 s_uD-r\log(1+e^D)\big]\,dq.
\]
The first two terms are at most
$h\log D'+\sum_j h_j\log(h_j/h)$.
By Jensen's inequality the remaining integral after subtracting this
constant is bounded by
\[
 h\log\int_0^1 D'\frac{e^{s_uD/h}}{(1+e^D)^{r/h}}\,dq
 =h\log\operatorname{B}(s_u/h,s_v/h).
\]
Monotone convergence removes the truncations.
The functions $g_j(y)=(1+|y|^{h/h_j})^{-rh_j/h}$
have supremum one by the two-term H\"older inequality, with equality
at opposite unit vectors. Their radial integrals attain the bound.
This proves the formula for $K$, the factor multiplying $C(S)$.

We next transfer the weighted inequality to the original one.
Take nonzero inputs of finite norms with $A(f)<\infty$.
Independently sample $X_i$ with densities
$f_i^{p_i}/\int f_i^{p_i}$, $i\in S$, and put
\[
 L_j(y)=\sum_{i\in S}r_{ij}\log|y-X_i|,
 \qquad g_j(y)= f_j(y)\exp(\E L_j(y)).
\]
The negative parts of the logarithms are integrable in expectation for
almost every $y$ by local integrability and Fubini. To see that the
positive parts with positive weights are integrable, fix a typical pair
$y,z$ of distinct points of positive value. Apply the inequality on $S$
after multiplying its $i$th input by
$|x-y|^{r_{iu}}|x-z|^{r_{iv}}$. The resulting norms are finite
by the bound on $A(f)$, first using truncations if necessary. This
implies the required logarithmic integrability at infinity.
Taking geometric means under the laws of the $X_i$ bounds these
norms from below and gives
\[
 A(f)\ge \frac{\prod_{i\in S}\norm{f_i}_{p_i}}{C(S)}
 \esssup_{y,z}g_u(y)g_v(z)|y-z|^r.
\]
Conversely Jensen's inequality and integration of level sets give
\[
 \int f_j^{p_j}
 \le \E\int g_j(y)^{p_j}\prod_{i\in S}|y-X_i|^{-p_jr_{ij}}\,dy
 \le \int g_j^\#(y)^{p_j}|y|^{-p_jR_j}\,dy,
\]
where $g_j^\#$ denotes the symmetric decreasing rearrangement.
Indeed the volume of an intersection of level sets is at most the
smallest individual volume, attained for concentric balls. The last
integral is finite by the weighted inequality and the supremum
comparison. If $R_j>0$ the first inequality is strict, since
$L_j(y)$ is nonconstant by independence and absolute continuity.
Thus $C(V)\le C(S)K$ and the product bound is strict for each tuple
when there is a crossing edge.

For the reverse bound choose compactly supported inputs on $S$ with
ratio arbitrarily close to $C(S)$, which is possible by truncation.
Shrink them about zero with the norm-preserving amplitudes. Tightness
preserves their internal supremum. In slots $j=u,v$ use the weighted
optimizers multiplied by $|y|^{-R_j}$ and restricted to a compact annulus.
On this annulus all crossing factors divided by their limiting powers
of $|y|$ tend uniformly to one. First shrink the inputs on $S$ and
then exhaust the punctured space by annuli to obtain $C(V)\ge C(S)K$.
When $N=4$, each proper nonempty tight set has two elements by
Theorem~\ref{thm:subset}. The same weighted computation with zero
weights evaluates $C(S)$.
\end{proof}

\subsection{A fixed anchor in the strict range}

For $I\subset V$ and $a_i^*\ge0$ define $\mathcal C(I,a^*)$ by restricting \eqref{eq:prod} to $I$ and inserting the factor $\prod_{i\in I}|x_i|^{a_i^*}$ inside the supremum. Put
\[
 b_{a^*}(J)=\sum_{i\in J}(\sigma_i-a_i^*)-R(J),\qquad J\subseteq I.
\]

\begin{lemma}\label{lem:anchored}
If $b_{a^*}(I)=0$, $|I|\ge2$, and $b_{a^*}(J)>0$ for every nonempty proper $J\subset I$, the anchored constant is finite and attained. The finite vertex formula and recovery of Theorem~\ref{thm:vertex} hold with the modifications below. When some $a_i^*>0$ compactness uses dilations only.
\end{lemma}
\begin{proof}
Suppose some $a_i^*>0$. In the scale argument let $N=|I|$, $D_0=R(I)+\sum_{i\in I}a_i^*$ and $P=\sum_{i\in I}1/p_i$. Use $b_{a^*}$ for the deficits, $c=(2N+2)^{-1/n}$ and $\eta=\min(1,(v/((2N+2)v_n))^{1/n})$. Keep the formulas for $C_0,M_0,h,L_0,v,c_0$ with these substitutions. Selecting the dyadic points also away from a ball of radius $c2^{k_i}$ at zero adds $\sum_i a_i^* k_i$ to $\Phi$ and gives \eqref{eq:gaps} with $b_{a^*}$. The unit-ball indicators still meet the required bound, so Lemma~\ref{lem:heights} and the choice of levels apply unchanged.

Adjoin the origin as a fixed vertex, with incident exponents $a_i^*$. The extended graph is connected by strictness and the presence of an anchor edge. In every $E_i$ use only points at distance at least $\eta$ from zero. For any edge involving two such points or one such point and the anchor, fill all remaining slots successively avoiding both the origin and all previous points by $\eta$. The estimate of $D_1$ applies with the extended graph. Hence we can use $D_2=1+(N+1)D_1$ without translating, including points of $E_i$ initially discarded. Repeating the argument for an arbitrary $x$ gives \eqref{eq:cap} with $|x|^{a_i^*}f_i(x)$ on the left, and with $d_i^*$ still the sum of the incident internal exponents. The displayed $B_i^*$ remains valid since $\eta\le1$. Use the spherical function associated to $|x|^{a_i^*}f_i(x)$ in \eqref{eq:sphere} and multiply $d\nu_i$ there by $|x|^{-p_i a_i^*}$. This measure is finite by $0<\sigma_i-a_i^*<d_i^*$, from the singleton and complement tests. The spherical kernel is unchanged. All compactness and vertex arguments now apply.
\end{proof}

\subsection{Factorization along critical chains}
The following result evaluates every finite boundary constant for multiplicative edge exponents $r_{ij}=w_iw_j>0$, including the equal-power problem of every order.

\begin{theorem}\label{thm:chain}
Suppose all $r_{ij}>0$ and the conditions of Theorem~\ref{thm:subset} hold. List the tight sets in increasing order,
\[
 \varnothing=S_0\subsetneq S_1\subsetneq\cdots\subsetneq S_k=V .
\]
Write $I_l=S_l\setminus S_{l-1}$ and $a_j^{(l)}=\sum_{i\in S_{l-1}}r_{ij}$ for $j\in I_l$. Suppose that for every $l>1$ the matrix $(r_{ij})_{i\in S_{l-1},\,j\in I_l}$ has rank one or $|I_l|=2$. Then
\begin{equation}\label{eq:factor}
 C_\times=\prod_{l=1}^k\mathcal C(I_l,a^{(l)}).
\end{equation}
Each factor lies in the strict anchored range. There is a nonzero extremizer if and only if $k=1$.
\end{theorem}
\begin{proof}
Two tight sets must be nested, since otherwise
\[
 b(S)+b(T)-b(S\cap T)-b(S\cup T)
  =\sum_{i\in S\setminus T,\,j\in T\setminus S}r_{ij}>0
\]
contradicts nonnegativity. The identity
$b_{a^{(l)}}(J)=b(S_{l-1}\cup J)-b(S_{l-1})$ for $J\subseteq I_l$ proves the strict tests for each block. Condition (ii) ensures that each block has at least two slots.

When $k>1$, split off the last block $T=I_k$ from $S=S_{k-1}$. For $|T|=2$ the factorization and nonattainment follow from Theorem~\ref{thm:boundarypair}. In the rank-one case put $a_j=a_j^{(k)}$ and write $r_{ij}=\lambda_i a_j$ for $i\in S,j\in T$ with $\sum_{i\in S}\lambda_i=1$. For inputs of positive finite norms and finite supremum, let $\mu_i$ be the probabilities proportional to $f_i^{p_i}dx$, and put $\nu=\sum_{i\in S}\lambda_i\mu_i$. Define
\[
 g_j(y)=f_j(y)\exp\left(a_j\int\log|y-z|\,d\nu(z)\right),\qquad j\in T.
\]
Fixing the exterior points, applying the sharp inequality on $S$ with all crossing powers attached to its inputs, and taking geometric means as in Theorem~\ref{thm:boundarypair} give
\begin{equation}\label{eq:peel}
 A(f)\ge\frac{\prod_{i\in S}\norm{f_i}_{p_i}}{C(S)}\,A_T(g),
\end{equation}
where $A_T$ uses only the internal edges of $T$. The same argument shows that $\nu$ has finite logarithmic moment at infinity. Indeed at a fixed typical tuple of exterior points of positive values the modified norms on $S$ are finite, giving a positive power moment in every slot. Local logarithmic integrability follows by Fubini.

For any common anchor $z$ write
\[
 U_{j,z}(y)=g_j(y)|y-z|^{-a_j},\qquad N_j(z)=\norm{U_{j,z}}_{p_j}.
\]
Translation in the anchored inequality gives
\[
 \prod_{j\in T}N_j(z)\le \mathcal C(T,a) A_T(g)
\]
for every $z$, by truncation if necessary. Each $N_j(z)$ is positive and finite. On some bounded positive-measure set $g_j$ is bounded below by a positive constant, so $N_j(z)\ge c_j(1+|z|)^{-a_j}$ for some $c_j>0$. Together with the product bound this gives $\log N_j\in L^1(\nu)$.

By construction $f_j$ is the pointwise geometric mean of $U_{j,z}$ under the same anchor law $\nu$ for every exterior index. Applying the arithmetic-geometric mean inequality to $(U_{j,z}/N_j(z))^{p_j}$ and integrating in $y$ yields
\[
 \log\norm{f_j}_{p_j}\le\int\log N_j(z)\,d\nu(z).
\]
Equality would force the normalized functions $U_{j,z}/N_j(z)$ to coincide almost everywhere for almost every pair of anchors. For distinct anchors the ratio of the two distances is constant only on a null set, a sphere or a hyperplane. Since $\nu$ has no atoms and $g_j$ is positive on a set of positive volume, the inequality is strict. Summing over $T$ and using \eqref{eq:peel} proves the upper bound $C(S)\mathcal C(T,a)$ and excludes attainment.

For the lower bound, take test functions on $S$ with bounded support and on $T$ supported on a compact annulus for the anchored problem. Shrink the former to zero with norm-preserving amplitudes. The internal ratio on $S$ is fixed by tightness, while the crossing factors divided by $\prod_{j\in T}|x_j|^{a_j}$ tend uniformly to one. Truncation of arbitrary near-extremizers justifies taking the product of sharp constants. Repeating on $S$ proves \eqref{eq:factor}. For $k=1$ use Theorem~\ref{thm:subset}.
\end{proof}

\section*{Acknowledgment}
I asked for open questions with a documented history of attention, an early comparison with the strongest available results and a search for general theorems beyond special cases. I also asked for independent checks of the proofs. Astra, an AI assistant from OpenAI, identified the remaining multilinear questions after the two-function result, developed the arguments and prepared the manuscript. Another instance of Astra checked the main arguments and contributed the occupation-time construction, its extension to unequal second parameters, the converse gap estimate, the order-statistic approximation and the sharp factorization with two remaining indices. The same instance derived the pooled tail bound, the critical density estimates and the uniform expansions of the profiles, and suggested the geometric mean refinement in the asymptotic formula.

\end{document}